\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=23mm,vmargin=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\ifdefined\pdftrailerid
\pdftrailerid{}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{tildewide}{02DC}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\fi
\hypersetup{
  linkbordercolor={0 0 0},
  citebordercolor={0 0 0},
  urlbordercolor={0 0 0},
  pdftitle={Sub-Cubic and Cubic Decision Moduli for Coherent Quantum Proofs, Signatures, and qCCA2 Encryption with Matching Structural Lower Bounds from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Coherent simulation-extractable proofs, randomized signatures, quantum chosen-ciphertext security, and structural modulus lower bounds from plain LWE},
  pdfdisplaydoctitle=true,
  bookmarksnumbered=true
}
\newcommand{\eprint}[1]{Cryptology ePrint Archive, \href{https://eprint.iacr.org/#1}{Report~#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{DOI:~#1}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\up}{\operatorname{up}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\Dig}{\operatorname{Dig}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Sub-Cubic and Cubic Decision Moduli for Coherent Quantum Proofs, Signatures, and qCCA2 Encryption with Matching Structural Lower Bounds from Plain LWE}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-02; revised 2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
From plain decision LWE with sub-cubic or cubic decision modulus, we construct
simulation-extractable noninteractive zero-knowledge proofs for NP, stateless randomized
signatures, and qCCA2 public-key encryption under coherent quantum access. The three
constructions share a local proof system, but each security experiment specifies what
the oracle retains and what counts as a replay. At dimension \(n\) the errors are bounded
centered binomials of standard deviation \(\Theta(\log n)\). With one challenge vector
per check, the decision modulus is \(q=\Theta(n^{5/2}(\log n)^6)\) for half words and
\(q=\Theta(n^3(\log n)^6)\) for full words. Proofs take \(\widetilde O(Jn^2+n^4)\) bits
for \(J\) bounded-arity predicates. Batching checks and recovering challenges along lines
gives \(q=\Theta(n^3(\log n)^{11})\), proofs of \(\widetilde O(Jn+n^2)\) bits, and
signatures of \(\widetilde O(n^2+(l+1)n)\) bits for \(l\)-bit messages.
The last commitment coordinate uses the larger modulus \(pq\). One reusable common
reference string suffices for all NP relations, without random oracles. We bound each
designated advantage or failure probability by \(8\alpha(P)\), eight times the decision
advantage at the stated row budget, with at most one forward execution and no final
additive error. This covers scheduled qZK, exact-answer matching
for qSE and qSS, strong signature counting, BU, sBU, and the Type-2, BZ, CEV, and
revised BGS encryption games separately. For four specified local interfaces, structural
lower bounds recover the powers \(n^{5/2}\) and \(n^3\) up to logarithmic factors.
\end{abstract}

\section{Introduction, Main Results, and Scope}\label{sec:intro}

Two ciphertexts in our construction can have the same header and different valid
bodies. Suppose the first is a challenge ciphertext. In the classical-pair experiment
of Boneh and Zhandry~\cite{bz}, decryption at the challenge recipient must still answer
on the second. In the consuming \mbox{Type-2} experiment~\cite{ghs16,gks21} it must reject both: the exclusion
covers the entire image of encryption with the challenge tape. A reduction that simply
rejects the header therefore needs a proof in one experiment and none in the other.

The same distinction between a call and its possible answers arises in simulation
extractability. Looking up a statement on the saved tape of a coherent call need not
mean that the statement had positive amplitude. Recording which basis inputs occurred
would itself change the call. We instead match classical outputs to eligible calls by
recomputing exact answers. Only when the test no longer reads the tape can we compare
averaged channels. This distinction will determine the order of the reductions.

What sets the plain decision-LWE modulus \(q\)~\cite{regev} needed by all three services?
The earlier construction of~\cite{peng-wu-v100} used a default modulus of
\(\widetilde O(n^5)\) (and \(\widetilde O(n^4)\) in a narrower profile), and the
subsequent revision~\cite{peng-wu-v120} lowered this to
\(q=\Theta(n^{7/2}(\log n)^{128})=o(n^4)\) with single-execution advantage loss
\(K\le8\). Two estimates in~\cite{peng-wu-v120} reached the same power \(n^{7/2}\) for different reasons.
Flat masks had to hide repeated translations of a seed, while interpolation at
unknown positions required a quadratic scan of the evaluation domain. Reducing just
one cost would leave the other at \(n^{7/2}\).

We change how checks share a challenge, keeping the bounded
centered-binomial integer error law \(\mathrm{Binomial}(2k^2,1/2)-k^2\) (variance
\(k^2/2\), standard deviation \(\Theta(\log n)\), deterministic support \([-k^2,k^2]\)) at
every dimension \(n\ge2\), where \(k=\max(16,\lceil\log_2 n\rceil)\).
\begin{itemize}
\item \emph{One vector per check.} When every repetition tests the same aggregate,
one inconsistent aggregate suffices to predict the entire vector. There is no hidden
set of positions to interpolate. Working in the ring \(\mathbb Z_{2^r}\) with a half-word alphabet
\(p=2^{\lceil k/2\rceil}=\Theta(\sqrt n)\) yields decision modulus
\(q=\Theta(n^{5/2}(\log n)^6)\); using a full-word alphabet \(p=2^k=\Theta(n)\) yields
\(q=\Theta(n^3(\log n)^6)\), and a bit-only specialization \(p=2\) achieves
\(q=\Theta(n^{5/2}(\log n)^6)\) even on the larger last commitment coordinate \(pq\). The
trade-off is proof length \(\widetilde O(Jn^2+n^4)\) for \(J\) bounded-arity predicates.
\item \emph{One vector per batch.} Batching gives proofs of \(\widetilde O(Jn+n^2)\)
bits and signatures of \(\widetilde O(n^2+(l+1)n)\) bits at
\(q=\Theta(n^3(\log n)^{11})\). Sums of independent triangular differences hide the
translations; an \(\ell_1\) cap with deterministic fallback preserves completeness on
every tape. We place the challenge on a square grid \(\mathbb K^2\). The punctured
lines through a target partition the other points. Once a scan identifies a line
with enough bad positions, interpolation needs only that line. Both mask width and
scan depth save a factor of \(\sqrt n\) at the level of polynomial exponents.
\end{itemize}
At the minimum admissible dimension \(n=2\) (\(k=16\), \(t=256\)), for example, the
elementary half-word profile uses bit-length \(w=128\) (\(M=384\), \(L=131{,}072\)), the
elementary full-word profile uses \(w=136\) (\(M=408\), \(L=131{,}072\)), and the compact
cubic profile uses \(w=604\) (\(M=1{,}812\), \(L=2^{55}\), and certified prime
\(p=221\cdot2^{81}+1\)). These numbers already signal that the constructions establish
asymptotic modulus exponents and constant advantage loss rather than practical parameter
sizes.

The exponents \(n^{5/2}\) and \(n^3\) also arise as necessary costs of specific local
interfaces. Class~F constrains the
elementary opening interface directly, forcing \(\Omega(n^3(\log n)^4)\) for full words and
\(\Omega(n^{5/2}(\log n)^4)\) for half words. Class~G constrains the smooth-mask,
uniform-aggregate-implication interface of the compact construction, forcing
\(\Omega(n^3(\log n)^5)\). Classes~O and~T analyze two independent gadget-projection
interfaces (outer parity lifts with fiberwise scalar separation and twin-slot rowwise
translated-noise overlap) arising in standalone signature and encryption
architectures~\cite{peng-wu-sig,peng-wu-cca}, yielding \(\Omega(n^3\sqrt w)\) and
\(q\gtrsim_{\log} n^{5/2}\sqrt{T_e}\), respectively.

\subsection{Main theorems and scope}

We use the integer error law of~\cite{peng-wu-v120} at each dimension, but assume
plain decision LWE separately at each modulus. We give the reductions and the
structural arguments here; neither relies on a transfer between moduli.

\begin{theorem}[Sub-cubic elementary and compact cubic coherent services from plain LWE]\label{thm:main}
For each profile in Table~\ref{tab:profiles}, assume separately the quantum hardness of
plain decision LWE at the specified decision modulus \(q\) with dimension \(n\),
polynomially many classical rows, one uniform secret, bounded centered-binomial errors of
variance \(k^2/2\) (where \(k=\max(16,\lceil\log_2 n\rceil)\)), and the quantum
auxiliary-input convention of Section~\ref{sec:law}. Then there exist a reusable,
relation-size-independent common reference string (CRS) for NP, a one-message
noninteractive proof system, stateless randomized signatures with independently generated
keys, and public-key encryption with independently generated keys, using no random oracle,
pairings, or obfuscation, such that:
\begin{enumerate}
\item \emph{Communication.} For \(J\) bounded-arity primary predicates, a complete
authenticated proof has the bit length in Table~\ref{tab:profiles}; in the compact cubic
profile, signatures for messages of bit length \(l\) have \(\widetilde O(n^2+(l+1)n)\)
bits. (The reusable public digit schedule is part of setup and is excluded from proof
length.)
\item \emph{Correctness and simultaneous real soundness.} Honest correctness and simulated
acceptance (including on false statements) hold on every random tape. Except with
probability at most \(2^{-8M}\) over real setup, where \(M=(n+1)\log_2 q\), all accepting
proofs decode to valid primary witnesses simultaneously for all statements.
\item \emph{Single-execution constant advantage loss with zero final additive error.}
Keys for all services may be published together, while one designated experiment from
Table~\ref{tab:games} is scored at a time (other independent ordinary services may be
generated locally). For every fixed polynomial clock, each designated quantity in
Table~\ref{tab:games} is bounded by
\[
 8\alpha(P)
\]
for all sufficiently large \(n\), with zero final additive term, where \(\alpha(P)\) is the
maximum absolute bit-probability gap of the constructed one-instance decision tests on at
most \(P\) rows (with both sign directions for absolute differences), each starting the
adversary at most once. The finite resource formulas and every-dimension short-tree
capacity convention are specified in Section~\ref{sec:loss}.
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering\small
\caption{Proof length and the two moduli. The last column bounds the decision modulus for the indicated interface.}\label{tab:profiles}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Profile & Decision modulus \(q\) & Last coordinate \(pq\) & Proof bits & Lower bound \\
\midrule
Compact & \(\Theta(n^3(\log n)^{11})\) & \(\Theta(n^4(\log n)^{13})\) & \(\widetilde O(Jn+n^2)\) & Class~G: \(\Omega(n^3(\log n)^5)\) \\
Full word & \(\Theta(n^3(\log n)^6)\) & \(\Theta(n^4(\log n)^6)\) & \(\widetilde O(Jn^2+n^4)\) & Class~F: \(\Omega(n^3(\log n)^4)\) \\
Half word & \(\Theta(n^{5/2}(\log n)^6)\) & \(\Theta(n^3(\log n)^6)\) & \(\widetilde O(Jn^2+n^4)\) & Class~F: \(\Omega(n^{5/2}(\log n)^4)\) \\
Bit only & \(\Theta(n^{5/2}(\log n)^6)\) & \(\Theta(n^{5/2}(\log n)^6)\) & \(\widetilde O(Jn^2+n^4)\) & No match claimed \\
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[htbp]
\centering\small
\caption{What each experiment scores. The raw weight counts computational comparisons with multiplicity, before the two slots for statistical error.}\label{tab:games}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}L{.46\linewidth}Yr@{}}
\toprule
Experiment & Quantity bounded & Raw weight \\
\midrule
Adaptive coherent qZK (full request schedules coins) & Absolute output gap & 3 \\
Strong coherent qSE and consequent qSS & Failure of exact-answer matching & 6 \\
Strong coherent signature counting; classical exact log & Counting failure; fresh triple, respectively & 4 \\
Message-level BU and pair-level sBU & Valid blind output probability & 4 \\
Type-2 (left/right, real/random, swap) and classical BZ pairs & Absolute output gap & 6 \\
CEV recorded-XOR circuit (\(m\ge1\)) or literal swap (\(m\ge4M\)) & Absolute real vs.\ recorded gap & 6 \\
Revised BGS purified equality with measured replay classes & Test win minus Fake cheat & 6 \\
\bottomrule
\end{tabularx}
\end{table}

Four distinctions govern the interpretation of the upper bound.
\begin{enumerate}
\item \emph{Decision modulus versus commitment modulus.} Only the plain decision-LWE
samples use modulus \(q\). The last coordinate of a scalar commitment locally uses
modulus \(pq\). In the bit-only profile, both \(q\) and \(pq\) are sub-cubic.
\item \emph{Advantage loss versus time and sample complexity.} The constant factor \(8\)
bounds advantage loss with at most one forward start of the adversary per selected test;
it does \emph{not} claim constant running-time or sample overhead. Likewise, \emph{zero
final additive error} does not mean that intermediate statistical distances vanish:
the reduction uses a decision comparison \(T_{\rm pay}\) for the
exact unconditioned decision law in two of the eight randomized slots to absorb all
nonzero intermediate statistical terms.
\item \emph{Single designated experiment.} There is no sum-of-games or joint-simulation
assertion across distinct experiments simultaneously. The four Feistel rounds in
Section~\ref{sec:bgs} belong exclusively to the tagged purified encryption game, not to
the encryption scheme itself.
\item \emph{Coherent oracle semantics.} The qZK simulator core is witness-free, but its
wrapper schedules coins by the entire valid request \((x,w')\). The qSE experiment
reserves legal addresses under the declared domain predicate (including zero-amplitude
addresses) and checks exact-answer matching on saved tapes. All assertions about coherent
functions use clean reversible operators or explicitly specified channels.
\end{enumerate}

The two explicit logarithmic powers in item~1 below refer to the every-key bound
evaluated at the full and half words of Table~\ref{tab:elem-params}. Their alphabet sizes
are \(p=2^k\) and \(p=2^{\lceil k/2\rceil}\), respectively. The subscript \(\log\)
records only the polynomial scale: the two scale inequalities alone would not imply
the displayed logarithmic powers. Both joint Class~F cases use the same repetition
regime, \(R\gtrsim_{\log} n\).

\begin{theorem}[Matching structural lower bounds]\label{thm:structural}
For the explicit local mathematical interfaces defined in Section~\ref{sec:obstruction}:
\begin{enumerate}
\item Every implementation belonging to Class~F (hidden binary globals, repeated
translated flat boxes, simultaneous zero-mask prediction, and \(R\) responses) requires
\(q=\Omega(p\sqrt t\,R(M+\log_2 p-1))\) at typical keys and
\(q=\Omega(pt\,R(M+\log_2 p-1))\) for every key. For \(R=M\), \(t=\Theta(\log^2 n)\), and
\(w=\Theta(\log n)\), evaluating the every-key bound at the full-word and half-word
alphabets \(p=2^k=\Omega(n)\) and \(p=2^{\lceil k/2\rceil}=\Omega(\sqrt n)\) of
Table~\ref{tab:elem-params} yields \(q=\Omega(n^3(\log n)^4)\) and
\(q=\Omega(n^{5/2}(\log n)^4)\), respectively, matching the
elementary full-word and half-word polynomial exponents up to two powers of \(\log n\).
\item Every implementation belonging to Class~O (read-once outer parity lift with fresh
difference masks, full weighted integer ball, fiberwise reserved scalar, and \(t_s=n^2\))
requires \(q=\Omega(n^3\sqrt w)\).
\item Every implementation belonging to Class~T (rowwise twin-slot evaluation with
statistical translated-noise overlap as in Section~\ref{sec:class-t}) requires
\(q\gtrsim_{\log} n^{5/2}\sqrt{T_e}\).
\item Every implementation belonging to Class~G (binary levels, bounded translated masks,
and uniform affine decoding implication over \(B\) variables as in
Section~\ref{sec:class-g}) requires \(q\ge c\,ptM\sqrt{RB/\ln(4R)}\) for an absolute
constant \(c>0\). At the compact parameters \(B\asymp n\), \(R\asymp n\log n\),
\(p\asymp n\log^2 n\), and \(t\asymp\log^2 n\), this yields \(q=\Omega(n^3(\log n)^5)\),
matching the compact cubic polynomial exponent up to six powers of \(\log n\).
\end{enumerate}
In particular, any common-modulus three-service suite containing at least one obligated
module in \(\mathcal C_3\) (full-word Class~F with \(R\gtrsim_{\log} n\), Class~O,
Class~T at \(T_e\gtrsim_{\log} n\), or Class~G with \(B,R\gtrsim_{\log} n\)) requires
\(q\gtrsim_{\log} n^3\), and any suite in \(\mathcal C_{5/2}\) (half-word Class~F
with \(R\gtrsim_{\log} n\) or Class~T at \(T_e\ge1\)) requires
\(q\gtrsim_{\log} n^{5/2}\). These lower bounds are
\emph{structural}: they constrain the stated local interfaces and do not assert universal
modulus optimality across arbitrary cryptographic constructions outside those classes.
\end{theorem}

Two properties of the local proofs recur in the reductions: simultaneous decoding
and hiding under challenges that depend on the masks. We first prove these properties
for individual checks. This lets us treat authentication and replay once, before
replacing individual checks by batches in Section~\ref{sec:compact}.

\section{Decision Law, Elementary Parameters, and Core Estimates}\label{sec:law}

The modulus must accommodate both an opening on the worst honest tape and the
accumulated error of a public computation. The first requirement is deterministic.
For the second, we bound a tail over public coins after fixing the decision samples.

\subsection{Decision law, profiles, and exact elementary parameters}\label{sec:params}

All logarithms are binary unless written \(\ln\), and \(\up(x)=2^{\lceil\log_2 x\rceil}\).
For every integer dimension \(n\ge2\), define
\[
 k=\max(16,\lceil\log_2 n\rceil),\qquad B=2^k,\qquad j=\lceil\log_2 k\rceil,\qquad t=k^2.
\]
The three elementary word profiles are parameterized by word length \(r\) and decision
modulus exponent \(w\) as in Table~\ref{tab:elem-params}, together with
\begin{equation}\label{eq:elem-params}
\begin{gathered}
 p=2^r,\quad q=2^w,\quad D=nw,\quad M=(n+1)w,\quad \delta=2^{-M},\\
 L=\up(256M),\quad W=\up(512Mr),\quad V=\up(8rW),\quad A=p(t+1)L,\\
 H=(2r+1)D,\qquad C_0=(2r+1)M(M+r)+4.
\end{gathered}
\end{equation}

\begin{table}[htbp]
\centering\small
\caption{Elementary profiles for \(n\ge2\), with \(k=\max(16,\lceil\log_2 n\rceil)\) and \(j=\lceil\log_2 k\rceil\).}\label{tab:elem-params}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcc@{}}
\toprule
Profile & Word length \(r\) & Decision exponent \(w\) \\
\midrule
Full word & \(k\) & \(3k+6j+64\) \\
Half word & \(\lceil k/2\rceil\) & \(\lceil 5k/2\rceil+6j+64\) \\
Bit only & \(1\) & \(\lceil 5k/2\rceil+6j+64\) \\
\bottomrule
\end{tabular}
\end{table}

The last commitment coordinate has modulus \(pq\), of asymptotic orders
\(n^4(\log n)^6\), \(n^3(\log n)^6\), and \(n^{5/2}(\log n)^6\) in the full-word,
half-word, and bit-only profiles, respectively. Only \(q\) enters the plain decision
samples. In particular, the bit-only profile keeps even the larger commitment coordinate
sub-cubic. All local arithmetic takes place over the ring \(\mathbb Z_p=\mathbb Z_{2^r}\)
without dividing by any nonunit.

\begin{lemma}[Elementary parameter margins]\label{lem:elem-margins}
For all \(n\ge2\) and all three profiles in Table~\ref{tab:elem-params}, we have
\(j\le k/2\), \(w\le 16k\), \(M\le 32Bk\), \(r\le k\le M\), and the strict inequalities
\begin{equation}\label{eq:margins}
 64AV<q,\qquad
 8M^2Ht^2(C_0+16M+2)<q^2,\qquad
 4(256MD)t+2<q.
\end{equation}
\end{lemma}

\begin{proof}
For \(k\ge16\) we have \(2^{\lfloor k/2\rfloor}\ge k\) by induction in steps of two
from the first even and odd cases. Thus \(j\le k/2\), \(w\le 3k+3k+64\le 16k\), and \(n\le B\) yields
\(M=(n+1)w\le 2B\cdot 16k=32Bk\). By the power-of-two rounding rules,
\(L<512M\), \(W<1024Mr\), and \(V<16rW\), while \(t+1=k^2+1\le 2k^2\). Multiplying gives
\(AV\le 2^{24}pM^2k^4\), so
\[
 64AV\le 2^{30}p(32Bk)^2 k^4=2^{40}pB^2k^6<2^{64}pB^2k^6\le q
\]
in all three profiles (since \(2^w\ge 2^{64}pB^2 2^{6j}\ge 2^{64}pB^2k^6\) for full and
half words, and \(p=2<2^{\lceil k/2\rceil}\) only strengthens the bound for bit-only).
For the second inequality, \(H=(2r+1)D\le 3kM\) and \(C_0+16M+2\le 8kM^2\), so
\[
 8M^2Ht^2(C_0+16M+2)\le 192k^6 M^5\le 2^8\cdot 2^{25}B^5k^{11}=2^{33}B^5k^{11}
 <2^{128}B^5k^{12}\le q^2.
\]
Finally, \(4(256MD)t+2\le 2^{10}M^2k^2+2<2^{21}B^2k^4<q\). Since \(B<2n\) for all
\(n\ge 2^{16}\) and \(k\le 2^j<2k\), the stated asymptotic orders of \(q\) and \(pq\)
follow immediately.
\end{proof}

\paragraph{Plain decision-LWE law.}
A decision instance consists of independent uniform top rows \(a\in\mathbb Z_q^n\) paired
either with independent uniform responses in \(\mathbb Z_q\), or with
\(a^T s+e\bmod q\) for a single uniform secret \(s\in\mathbb Z_q^n\) and independent
centered-binomial errors
\[
 e=\wt(2t\text{ fair bits})-t\in[-t,t].
\]
Thus \(|e|\le t\) holds deterministically on every tape, with mean zero and variance
\(t/2=k^2/2\). For any binary test \(T\), write
\[
 g(T)=\Pr_{U}[T=1]-\Pr_{\mathrm{LWE}}[T=1].
\]
When disjoint blocks of rows require independent uniform secrets, adding each block's top
matrix times a fresh independent uniform shift vector to its responses yields independent
uniform secrets conditional on \(s\), with a conditional law constant in \(s\); in uniform
mode the responses remain independent uniform. A block may retain one common secret across
all its rows. We never reuse a decision row to generate independent challenges, and every
programmed matrix offset in a decision test is known locally.

\paragraph{Encodings, capacities, and clocks.}
All finite strings use typed, injective encodings. Nonnegative variable lengths and counts
are encoded by the length of their minimal binary representation in unary, followed by a
zero bit and the binary word (zero uses one digit). Variable-length strings carry length
prefixes and variable lists carry counts. Fixed-width fields are little-endian, signed
integers use interval offsets from their minimum allowed value, tuples follow fixed public
index orders, and padding bits are explicitly checked to be zero. Every parser rejects
invalid lengths, out-of-range codes, nonzero padding, type mismatches, and trailing bits
before allocating memory from untrusted counts. Capacities cover all legal inputs and
outputs of each call alongside a distinct failure symbol. All sampling uses finite fair
coin flips; classical declarations and disclosures are measured. Fix any polynomial clock
bounding every branch, capacity, and explicit circuit. The adversary's quantum auxiliary
state is independent of fresh setup and challenge randomness, and all algorithms are
uniform given the public parameters and clock.

\subsection{Three elementary estimates}\label{sec:three-est}

The first estimate allows the observer to see partial information about a seed.
The second turns disagreement on a subspace into a bound on a final bit probability.
The last one allows the magnitude of a digit error to depend on earlier digits.

\begin{lemma}[Subset-sum leftover hash]\label{lem:lhl}
Let \(G_0\) be a finite product group of size \(N_0\), let \(C'\) have \(L\) independent
uniform columns in \(G_0\), and let \((R,Y)\) be jointly independent of \(C'\) with
\(R\in\{0,1\}^L\). If \(U\) is independent and uniform in \(G_0\), then the expected
fixed-matrix total variation distance satisfies
\begin{equation}\label{eq:lhl}
 \mathbb E_{C'}\bigl[\TV\bigl((Y,C'R),\,(Y,U)\bigr)\bigr]
 \le\frac12\sqrt{N_0\,\mathbb E_Y\sum_{x\in\{0,1\}^L}\Pr[R=x\mid Y]^2}.
\end{equation}
Adding any translation fixed given \(C'\) preserves~\eqref{eq:lhl}.
\end{lemma}

\begin{proof}
For distinct \(x,x'\in\{0,1\}^L\), some coordinate of \(x-x'\) equals \(\pm1\), a unit
in every cyclic factor of \(G_0\). Exposing that column last gives
\(\Pr_{C'}[C'x=C'x']=1/N_0\). Conditioning on
\(Y=y\), write \(p_{C',y}(g)=\Pr[C'R=g\mid C',Y=y]\). Expanding the squared deviation from
uniform gives
\begin{align*}
 \mathbb E_{C'}\sum_{g\in G_0}\Bigl(p_{C',y}(g)-\frac1{N_0}\Bigr)^2
 &=\mathbb E_{C'}\sum_{x,x'}\Pr[R=x\mid y]\Pr[R=x'\mid y]\mathbf 1_{C'x=C'x'}-\frac1{N_0}\\
 &\le\sum_x\Pr[R=x\mid y]^2.
\end{align*}
By Cauchy--Schwarz first over \(g\in G_0\) and then over \((C',Y)\),
\[
 \mathbb E_{C',Y}\frac12\sum_{g\in G_0}\Bigl|p_{C',Y}(g)-\frac1{N_0}\Bigr|
 \le\frac12\sqrt{N_0\,\mathbb E_{C',Y}\sum_{g}\Bigl(p_{C',Y}(g)-\frac1{N_0}\Bigr)^2},
\]
yielding~\eqref{eq:lhl}. Translation fixed given \(C'\) permutes \(G_0\) bijectively.
\end{proof}

\begin{lemma}[Clean XOR, subspace disagreement, and contraction]\label{lem:quantum-tools}
Every classical function with explicit polynomial-size circuit admits a clean reversible
XOR realization that computes gate outputs, XORs only the answer into the target, and
uncomputes scratch. If two isometries agree on the orthogonal complement of a subspace on
which an entering pure state has squared norm \(b\), then the resulting pure states differ
in Euclidean norm by at most \(2\sqrt b\), and any subsequent common channel followed by
any measurement has output probability difference at most \(2\sqrt b\).
\end{lemma}

\begin{proof}
Storing each gate value in a fresh register lets us reverse the circuit after the
answer XOR. Only the prescribed target changes. For unit vectors \(u,v\), restricting
the difference of the two projectors to \(\operatorname{span}\{u,v\}\) shows that the
trace distance between \(|u\rangle\langle u|\) and \(|v\rangle\langle v|\) is
\(\sqrt{1-|\langle u,v\rangle|^2}\le\|u-v\|\). If \(U_0,U_1\) agree on \((\operatorname{im}
\Pi)^\perp\) and \(\|\Pi\psi\|^2=b\), then
\(\|(U_0-U_1)\psi\|=\|(U_0-U_1)\Pi\psi\|\le 2\sqrt b\). Mixed inputs purify by adjoining a
spectral index, and classical histories are stored in orthogonal registers (producing
subnormalized branch weights). Pulling back any final effect through a common
continuation yields an effect whose expectation gap is bounded by trace distance.
Averaging over classical randomness and applying Cauchy--Schwarz allows replacing \(b\) by
its expectation. When subsequent operations are identical, classical inputs can also be
coupled with failure probability equal to their total variation distance by first sampling
the shared minimum mass.
\end{proof}

\begin{lemma}[Conditional signed-digit tail]\label{lem:azuma}
Let \(X_1,\ldots,X_s\) be a sequence of real random variables adapted to a filtration such
that, conditional on the past, each \(X_i\) is either \(0\) or a fair sign
\(\pm a_i\) with predictable \(|a_i|\le t\). Then for every \(u>0\),
\[
 \Pr\Bigl[\Bigl|\sum_{i=1}^s X_i\Bigr|\ge u\Bigr]
 \le 2\exp\Bigl(-\frac{u^2}{2st^2}\Bigr).
\]
\end{lemma}

\begin{proof}
The conditional moment bound does not depend on the past. Indeed, for real
\(\lambda\) and \(|a|\le t\), comparing power series using
\((2m)!\ge 2^m m!\) gives \(\cosh(\lambda a)\le\exp(\lambda^2 a^2/2)\le\exp(\lambda^2
t^2/2)\). Iterating conditional expectations yields
\(\mathbb E[\exp(\lambda\sum_{i=1}^s X_i)]\le\exp(\lambda^2 st^2/2)\). Applying Markov's
inequality to both \(\pm\sum X_i\) with \(\lambda=u/(st^2)\) gives the bound.
\end{proof}

\section{Elementary Local Proof System}\label{sec:local}

The verifier sees a mask and one of two openings. A secret decoding row lets us
predict whether the first opening could pass, without seeing either opening. If the
second passes when we predicted the first, the check determines a relation on the
decoded values. We exploit this asymmetry one check at a time.

\subsection{Local arithmetic and scalar commitments}\label{sec:commit}

A \emph{wire key} \(K=(C,y,\beta)\) consists of a uniform matrix
\(C\in\mathbb Z_q^{n\times L}\), a row \(y\in\mathbb Z_q^L\) drawn either as
\(y^T=v^TC+e^T\bmod q\) from the decision law of Section~\ref{sec:params} (\emph{decoding
mode}) or uniformly in \(\mathbb Z_q^L\) (\emph{hiding mode}), and an independent uniform
dither vector \(\beta\in\mathbb Z_p^L\). Lifting \(C,y,\beta\) canonically to integers,
the additive scalar commitment map is
\begin{equation}\label{eq:commitment}
 E_K(x;s)=\bigl(Cs\bmod q,\;(py^T+\beta^T)s+qx\bmod pq\bigr),\qquad
 x\in\mathbb Z_p,\; s\in\mathbb Z^L.
\end{equation}
Changing lifts of \(y\) in the last coordinate or of \(Cs\) in the residual below
changes the respective integer expression by a multiple of \(pq\). In
decoding mode, for any pair \((u,z)\in\mathbb Z_q^n\times\mathbb Z_{pq}\) define the
residual
\[
 Z=z-pv^Tu\bmod pq
\]
and decode by writing \(Z=qx+\epsilon\bmod pq\) with \(-q/2\le\epsilon<q/2\). For an
actual opening \(E_K(x;s)\),
\[
 Z=qx+(pe^T+\beta^T)s\bmod pq,
\]
so its signed displacement satisfies
\[
 |(pe^T+\beta^T)s|\le p(t+1)L\|s\|_\infty=A\|s\|_\infty,
\]
valid for arbitrary signed integer seeds \(s\in\mathbb Z^L\). In hiding mode, the columns
of \((C;py^T+\beta^T)\) are exactly independent and uniform in
\(\mathbb Z_q^n\times\mathbb Z_{pq}\), a product group of order \(2^{M+r}\). The proof
system uses a main key \(K\) and optionally an independent witness key \(K_w\).

\paragraph{Primary relations and arithmetic compilation.}
A primary relation consists of \(J\ge1\) Boolean predicates of arity at most three given
by explicit truth tables, bit references, and constants. Renumber the at most \(3J\)
private positions densely, inserting tautologies to keep otherwise unused witness
positions, and declare a witness prefix. Any NP verification computation unrolls for its
time bound into step configurations connected by Boolean gates with a pinned acceptance
bit; deterministic intermediate wires may be computed from the original witness (or
included in the witness). A conjunction implements a batch, an empty test receives a true
dummy, and malformed raw descriptions compile to a rejecting predicate of private width
zero while retaining their literal bytes. Valid descriptions have raw length
\(O(J\log(2J))\); malformed inputs are charged their literal length.

We compile predicates into addition, subtraction, constants, equality, and multiplication
over \(\mathbb Z_p=\mathbb Z_{2^r}\). A variable \(x\in\mathbb Z_p\) is Boolean if and
only if \(x^2=x\bmod 2^r\), since \(\gcd(x,x-1)=1\) forces \(2^r\) to divide one factor.
AND and NOT gates realize every truth table by disjunction over satisfying rows. In any
OR clause both branches are evaluated, testing only the final OR bit; an unused branch
receives zero source inputs and its genuine computed intermediate values, with comparison
flags permitted to be false. Primary private inputs committed under \(K_w\) are copied to
\(K\) through equality links, with Booleanity tested on the main copies; no product gate
uses \(K_w\).

Authorization and consistency statements also require public matrix-vector products
with binary inputs modulo \(2^b\). We pack integers into little-endian \(r\)-bit words
and pad the top word. Each binary input bit selects its public addend. For a word sum
\(z=x+y+c\bmod p\), formed using an intermediate sum variable, the outgoing carry is
\[
 [z<x]\;\lor\;\bigl(c\land[z=x]\bigr).
\]
Indeed, when \(x+y+c<p\) we have \(z\ge x\) with equality only if \(y=c=0\); when
\(x+y+c\ge p\) we have \(z\le x\) with equality only if \(y=p-1\) and \(c=1\). Enforce
word bits via Horner doubling and addition, pin constants, and execute bit comparisons
from the most significant bit using equality-so-far and less-than flags. The \(r\)-bit
representation is unique; truncating the top word after summation computes products both
modulo \(q\) and modulo \(pq\). Thus the word profiles perform arithmetic natively over
\(\mathbb Z_{2^r}\) (and ordinary Boolean circuits also suffice).

The compiled circuit consists of linear gates (sum of absolute nonconstant
coefficients at most three, covering doublings, copies, and constant pins), product gates
\(xy=z\), and cross-key equality links. We give a wire used in several gates one copy
per incident gate and join the copies by an equality chain, adding tautologies if
needed. Each variable then appears in at most three gates, counting repeated uses
within a gate once. This incidence bound will also control the cost of hiding.
\begin{itemize}
\item For each variable \(x\), publish level commitments \(U_l=E(2^l x;s_l)\) on its key
for \(0\le l<r\) with independent binary seeds \(s_l\in\{0,1\}^L\) (the \emph{globals}).
\item For each global \(U_l\), add a validity check (arbitrary symbol), and for each
\(0\le l<r-1\) add a doubling zero-check on \(U_{l+1}-2U_l\).
\item For each linear gate, add a zero-check on the specified combination of level-zero
globals (including \(E(c;0)\) for constants). For each link, add an equality check on the
two level-zero globals. For each product gate \(xy=z\), add a product check using all \(r\)
levels of \(x\) and \(y\) and level zero of \(z\).
\end{itemize}
Each global therefore participates in at most six checks (validity, up to two doubling
checks, and up to three gate checks). Every aggregate stays on its own key, and on honest
tapes all linear and doubling aggregate seeds have \(\ell_\infty\) norm at most \(3\).

\subsection{One challenge vector per check}\label{sec:openings}

All repetitions of a check concern the same aggregate. What varies is the mask:
each check receives \(M\) independent mask repetitions and a single \(M\)-bit public
challenge computed in Section~\ref{sec:digits} solely from the check type, key choices,
and that check's own mask commitments. The prover sends globals, then masks, then
responses in fixed public order. Every mask uses an independent seed uniform on
\([-W/2,W/2-1]^L\), except the final product mask, which uses \([-V/2,V/2-1]^L\); these
are the exact zero-opening boxes. On challenge bit \(1\), responses must lie in
\([-W,W]^L\), except the final product response, which lies in \([-2V,2V]^L\). The
verifier checks all commitment equations, symbol rules, and coordinate bounds. Each
coordinate is encoded relative to its interval minimum in the minimal sufficient fixed bit
width, rejecting out-of-range values, and responses are zero-padded to the maximum of the
bit-\(0\) and bit-\(1\) lengths, reserving \(r\) bits per opened symbol (including checked
zero slots).

\begin{itemize}
\item \emph{Single-aggregate checks.} For an aggregate \(U=E(x;s)\), send \(F=E(a;u)\)
with \(a\in\mathbb Z_p\) uniform for validity, \(a=0\) for zero tests, and one shared
uniform \(a\) with independent masks on both keys for links. On bit \(0\), open \(F\) to
\((a,u)\); on bit \(1\), open \(U-F\) to \((x-a,s-u)\). Zero tests enforce zero symbols on
both sides, and links enforce matching symbols across keys. Honest bit-\(1\) seeds have
\(\ell_\infty\) norm at most \(3+W/2\le W\).
\item \emph{Product checks.} For \(xy=z\), draw independent uniform \(a,b\in\mathbb Z_p\)
and send
\[
 F_l=E(2^l a;u_l),\qquad G_l=E(2^l b;v_l)\quad(0\le l<r),\qquad J_*=E(ab;h_*).
\]
On bit \(0\), open all masks under these symbol rules. On bit \(1\), send
\(d=x-a\bmod p\) and \(e=y-b\bmod p\), open \(U_{x,l}-F_l\) and \(U_{y,l}-G_l\) to
\((2^l d, s_{x,l}-u_l)\) and \((2^l e, s_{y,l}-v_l)\), and using the binary digits
\(d_l,e_l\in\{0,1\}\) of \(d,e\) open
\begin{equation}\label{eq:prod-open}
 U_{z,0}-J_*-\sum_{l=0}^{r-1}(e_l F_l+d_l G_l)
 =E\Bigl(de;\;s_{z,0}-h_*-\sum_{l=0}^{r-1}(e_l u_l+d_l v_l)\Bigr).
\end{equation}
Identity~\eqref{eq:prod-open} holds because
\(ab+ea+db+de=(a+d)(b+e)\bmod p\), and its honest seed has \(\ell_\infty\) norm at most
\(1+V/2+rW\le 2V\).
\end{itemize}
Consequently, every-tape completeness holds unconditionally, even on hiding keys. (Using
unsigned masks with the same bit-\(1\) bound would fail at doubling when an aggregate seed
coordinate is \(-2\) and its mask coordinate is \(W-1\).)

\paragraph{Prediction and decoding.}
Suppose the wire keys are in decoding mode. For a given repetition of a check,
\emph{predict bit \(0\)} if and only if every mask residual decodes within \(A\) times its
box width of its decoded center (i.e., within \(AW\) for ordinary masks and \(AV\) for
\(J_*\)) and all bit-\(0\) symbol rules hold on the decoded centers. This rule reads no
openings. Every accepting bit-\(0\) response forces prediction \(0\). Whenever a
repetition has prediction \(0\) and an accepting bit-\(1\) response, adding the mask
residuals and bit-\(1\) residuals modulo \(pq\) yields:
\begin{itemize}
\item A validity global lies within \(2AW\) of a decoded center; a linear or doubling
residual lies within \(2AW\) of zero modulo \(pq\); a link has matching centers on both
keys with errors at most \(2AW\).
\item For a product, the two level-zero inputs decode to \(a+d\) and \(b+e\) (for the
predicted \(a,b\)) with errors at most \(2AW\), and the output decodes to \((a+d)(b+e)\)
with error at most \(3AV+2rAW\le 4AV\) by~\eqref{eq:prod-open}.
\end{itemize}
Every radius above is strictly below \(q/2\) by~\eqref{eq:margins}. Here and throughout,
distance modulo an integer means minimum absolute displacement among lifts. If every check
possesses at least one repetition with prediction \(0\) and accepting bit-\(1\) response,
then all globals have errors at most \(2AW\), and subtracting individual errors from any
doubling or linear residual leaves a multiple of \(q\) within \(8AW<q\) of zero modulo
\(pq\), forcing the decoded relation modulo \(p\) to hold. Links and products already
enforce equality and multiplication, so level zero recovers a satisfying assignment by
copy chains and gate induction. Therefore, in any accepting proof of a false statement,
there exists at least one check in which \emph{all \(M\) challenge bits equal their
predictions}, because no accepting bit-\(0\) repetition can have prediction \(1\). All
\(M\) repetitions of a check test the same aggregate condition, avoiding interpolation over
a hidden subset of positions.

\subsection{Public challenge generation and simultaneous soundness}\label{sec:digits}

The verifier cannot run the predictor directly, since the wire secrets are hidden.
Instead it evaluates the predictor on public matrices and shifts the last coordinate
by half the modulus. We show that the shift prevents agreement with the prediction.

Let \(G\in\mathbb Z_q^{(n+1)\times M}\) be the binary gadget matrix~\cite{mp12} having as
its \(M\) columns the powers of two in each of the \(n+1\) coordinates, so \(G[z]=z\bmod q\)
on the canonical bit expansion \([z]\in\{0,1\}^M\) of any \(z\in\mathbb Z_q^{n+1}\). Concatenate the at most \(2D\)
secret bits of the wire keys as \(\chi\). In \emph{programmed mode}, publish matrices
\[
 B_i=U_i+\chi_i G\in\mathbb Z_q^{(n+1)\times M}
\]
where the columns of \(U_i\) across all \(i\) are transposed plain decision samples sharing one
independent uniform secret \(\tau\in\mathbb Z_q^n\) with response in the last row; thus
\(\nu=(-\tau,1)\) satisfies \(\nu^T U_i\equiv e_i^T\pmod q\) with centered entries
\(|e_{i,j}|\le t\). In \emph{uniform mode}, publish independent uniform matrices \(B_i\).
In both modes, publish \(M^2H\) independent fair bits indexed by output coordinate, read
layer, and digit index. One decision comparison switches all \(B_i\) simultaneously when
wire secrets are local; once the \(B_i\) are uniform, wire keys can be switched
independently.

For each predicted bit \(j'\in\{1,\ldots,M\}\), construct a public binary branching
program reading secret bits \(\chi_i\). To compute a residual modulo \(pq\), initialize at
the commitment's last coordinate and subtract \(p2^b u_a\bmod pq\) when bit \(b\) of
coordinate \(a\) of the relevant wire secret is \(1\) (\(D\) reads per mask). Each
repetition inspects at most \(2r+1\) masks while maintaining a constant number of
residues, base symbols, counters, and Boolean flags (a product stores \(a,b\) and checks
\(2^l a,2^l b\); a link reads both keys). Thus \(H=(2r+1)D\) read layers suffice, padding
shorter checks with identical-child dummy reads. Because every stored word ranges over a
polynomial domain, enumerating configurations per layer with deterministic arithmetic
between reads produces a polynomial-width, polynomial-time branching program whose mask
order, dummy reads, and transitions are completely independent of the public digit bits
and take no arbitrary gate list as input.

Given a vector \(z\in\mathbb Z_q^{n+1}\) and \(M\) assigned fair bits, define the
\emph{signed-digit decomposition} \(\sd(z)\in\{-1,0,1\}^M\) coordinatewise from low bit to
high bit with initial carry \(c=0\): for bit \(b\) and carry \(c\), set \(c'=(b+c)/2\) if
\(b+c\) is even, and set \(c'\) to the assigned fair bit otherwise; emit digit
\(b+c-2c'\in\{-1,0,1\}\), dropping final carries. Telescoping gives
\(G\,\sd(z)\equiv z\pmod q\), and every nonzero digit is a conditionally fair sign. Within
each output index \(j'\) and layer, every state, check, and proof shares the same \(M\)
assigned bits.

For output \(j'\), we evaluate the branching program homomorphically in the GSW
branching-program framework~\cite{gsw13,bv14,ps}: label each terminal node by its output bit
times column \(G_{j'}\), and working backwards, label an internal node reading \(\chi_i\)
with child labels \(z_0,z_1\) by
\[
 z=z_0+B_i\,\sd(z_1-z_0)\bmod q.
\]
Sum the \(M\) root labels to obtain \(Z_*\in\mathbb Z_q^{n+1}\), and define the public
challenge vector
\[
 c=\bigl[Z_*+(q/2)e_{n+1}\bigr]\in\{0,1\}^M,
\]
where \(e_{n+1}\) is the \((n+1)\)-st standard basis vector.

\begin{proposition}[Simultaneous elementary soundness]\label{prop:elem-sound}
Under programmed real setup, with probability at least \(1-\delta^{16}\) over the public
digit schedule (for any fixed underlying wire keys and evaluation samples), no valid local
check input of a false statement can satisfy \(c=b^\circ\), where \(b^\circ\in\{0,1\}^M\)
is its vector of predicted bits. Consequently, with probability at least \(1-\delta^{16}\)
over real setup, every accepting local proof simultaneously decodes to a satisfying
assignment.
\end{proposition}

\begin{proof}
Fix the underlying wire keys, secrets, and decision samples, leaving only the public digit
bits random. For any fixed local check input, the actual secret \(\chi\) determines a
unique selected path in each of the \(M\) programs. Substituting \(B_i=U_i+\chi_i G\) at
each selected node cancels \(\chi_i(z_1-z_0)\) and telescopes along the selected path to
\[
 \nu^T(Z_*-Gb^\circ)\equiv E_*\pmod q,
\]
where \(E_*\) is the integer sum of \(M\cdot H\) inner products between error rows of
\(U_i\) and the signed digits emitted along the selected path (unselected paths contribute
nothing). Sharing digits between nodes in a layer causes no extra factor: the path
is already fixed. We expose layers backwards, independently for each output. The
child labels \(z_0,z_1\) are then fixed before we expose the selected node's \(M\)
bits in carry order. Lemma~\ref{lem:azuma} with \(s=M^2H\) terms yields
\[
 \Pr\bigl[|E_*|\ge q/2\bigr]\le 2\exp\Bigl(-\frac{q^2}{8M^2Ht^2}\Bigr).
\]
A valid local check input consists of at most \(M(2r+1)\) mask commitments of \(M+r\) bits
each plus four flag bits identifying the check type and key choices, giving at most
\(2^{C_0}\) valid inputs (malformed encodings are rejected). By~\eqref{eq:margins},
\(q^2/(8M^2Ht^2)>C_0+16M+2\), so a union bound over all \(2^{C_0}\) inputs bounds the bad
event by
\[
 2^{C_0+1}\exp\bigl(-(C_0+16M+2)\bigr)<\delta^{16}.
\]
Whenever \(|E_*|<q/2\), the equality \(c=b^\circ\) would imply
\(Z_*+(q/2)e_{n+1}\equiv Gb^\circ\pmod q\), hence
\(E_*\equiv\nu^T(Z_*-Gb^\circ)\equiv -q/2\pmod q\), a contradiction. The decoding
conclusion now follows from Section~\ref{sec:openings}, without measuring any coherent
query address or unioning over circuits, statements, or adversary queries.
\end{proof}

\subsection{Mask-dependent assignment hiding}\label{sec:hiding}

Conditioning on a public challenge could bias precisely the masks we need to hide
the assignment. We sum over candidate challenges instead. Only checks incident to
the global being changed need to be compared before normalization.

\begin{proposition}[Elementary statistical assignment hiding]\label{prop:elem-hiding}
Let \(v_0\) count globals (including all levels), let \(b_0\) count checks, and put
\(S=100(1+v_0+b_0)(1+Mr+L)\). Whenever the main key \(K\) is in hiding mode and the
witness key \(K_w\) is either in hiding mode or fixed in decoding mode with an unchanged
witness assignment, there exists a random variable \(\Theta\in[0,1]\), depending solely on
the hiding keys (uniformly over circuits, local challenge functions, and assignments),
such that for any two satisfying assignments (agreeing on \(K_w\) if \(K_w\) decodes),
the honest local proof distributions \(\pi_0,\pi_1\) satisfy
\begin{equation}\label{eq:hiding}
 \TV(\pi_0,\pi_1)\le S\Theta,\qquad \mathbb E[\Theta]\le\delta^8.
\end{equation}
\end{proposition}

\begin{proof}
We first regard the global commitments and their binary seeds as separate inputs.
For each check we define a positive measure by summing over all \(2^M\) proposed challenge patterns
\(c\in\{0,1\}^M\): for each bit \(c_m=0\), sample the honest zero opening and reconstruct
the masks; for each bit \(c_m=1\), draw uniform symbol differences for validity and links
(shared across the two keys of a link), zero for zero tests, and independent uniform
\(d,e\in\mathbb Z_p\) for products; draw displayed bit-\(1\) seeds as aggregate seeds
minus fresh independent mask boxes and reconstruct the masks by subtracting displayed
commitments. For the last product mask, first draw the independent translate
\[
 s_*=s_{z,0}-\sum_{l=0}^{r-1}(e_l s_{x,l}+d_l s_{y,l})-h_*,
\]
set the displayed last seed to
\(s_*+\sum_{l=0}^{r-1}(e_l s'_{x,l}+d_l s'_{y,l})\) using the displayed differences
\(s'\), and reconstruct \(J_*\) from~\eqref{eq:prod-open} after \(F_l,G_l\). Retain the
tuple only if the recomputed public challenge equals the proposed pattern \(c\). At any
satisfying assignment, for every fixed \(c\) the symbol translations are bijections and
the triangular map on \(s_*\) is exact, so restricting to the recomputed pattern
partitions the honest randomness and recovers the exact honest probability law. Checks are
conditionally independent given globals and seeds.

For each hiding key \(K'\), let \(d_{K'}\) denote the fixed-key total variation distance
between \(E_{K'}(0;s)\) on uniform \(s\in\{0,1\}^L\) and uniform in
\(\mathbb Z_q^n\times\mathbb Z_{pq}\). Because every mask box is the sum of an even
integer vector and independent fair low bits, replacing any reflected or translated mask
commitment on \(K'\) by an independent uniform element costs at most \(d_{K'}\). For the
marginal mass of a single check, fix the pattern \(c\) and proposed symbols, and replace
all reconstructed masks on hiding keys by independent uniform elements (in a product,
expose the input boxes before \(J_*\), leaving \(h_*\) fresh). At a link with an unchanged
decoding witness key, averaging the shared symbol reproduces the honest decoding-side mask
law independently of the hiding side. The resulting idealized first-message law is
independent of \(c\), so its agreement probabilities across all \(2^M\) patterns sum to
\(1\). Writing \(d_\Sigma=\sum_{K'}d_{K'}\) over hiding keys, the total mass of any single
intermediate check deviates from \(1\) by at most \(a=3Mr2^M d_\Sigma\). Normalize each
check individually (assigning a fixed distribution if its mass is zero); honest endpoints
are unaffected. Whenever \(a\le 1/48\), removing normalization on at most six incident
checks changes half-\(\ell_1\) mass by at most \(16a\), because their product mass lies in
\([(1-a)^6,(1+a)^6]\) and \(6a/(1-6a)\le 16a\).

We can now change the symbol of one global on a hiding key \(K'\), resampling its binary seed
\(s\in\{0,1\}^L\) while keeping all other seeds fixed. We undo normalization on its at
most six incident checks only. Given their proposed patterns and symbols, each
independent box observation involving \(s\) has the form
\(\lambda s+\text{fixed}-\text{box}\) (up to sign), where \(|\lambda|\le 3\) for
ordinary observations and \(|\lambda|\le 1+2r\) for \(s_*\) (even allowing repeated inputs
within a gate). Since \(V\ge 8rW\), every coordinate ratio satisfies \(|\lambda_j|/W_j\le
3/W\) across all at most \(6M(2r+1)\) observations. For each coordinate of \(s\), the two
product supports for \(s_i=0\) and \(s_i=1\) have equal size and intersection fraction
\[
 \omega=\prod_j\Bigl(1-\frac{|\lambda_j|}{W_j}\Bigr)
 \ge 1-\frac{18M(2r+1)}{W}\ge\frac34,
\]
since \(W\ge 512Mr\) implies \(18(2r+1)/(512r)\le 54/512<1/4\). Coordinates factor, so the
entire joint observation tuple can be simulated by postprocessing a common erasure channel
that independently reveals each bit \(s_i\) with probability \(1/4\): retain a revealed
bit with probability \(4(1-\omega)\in[0,1]\) and sample uniformly on its exclusive side of
the support; otherwise sample uniformly on the common intersection.

Let \(\gamma_{K'}\) be the fixed-key total variation distance between \((Y(s),E_{K'}(0;s))\)
and \((Y(s),U)\), where \(Y(s)\) is this erasure channel output and \(U\) is independent
uniform. For each of the \(2^{6M}\) incident pattern tuples and both symbol values,
replacing the changed global commitment by an independent uniform element given the
observations costs at most \(\gamma_{K'}\) (a fixed symbol shifts the commitment
bijectively). After replacement, both symbol laws coincide, and all remaining aggregates,
triangularly transformed responses, reconstructed masks, and challenge-agreement
restrictions are common postprocessings, while nonincident checks remain common normalized
kernels. Because restriction and postprocessing contract half-\(\ell_1\) distance even on
positive measures, the per-global transition cost is at most
\[
 \Theta=\min\Bigl\{1,\;48a+2^{6M+1}\sum_{K'}\gamma_{K'}\Bigr\}
\]
(which also holds trivially if \(a>1/48\)). The other checks have mass one, so these
discrepancies do not multiply across the circuit.

The erasure channel has per-coordinate expected posterior collision probability
\((1/4)\cdot 1+(3/4)\cdot(1/2)=5/8\), hence \((5/8)^L\le 2^{-L/2}\) across \(L\)
coordinates. Lemma~\ref{lem:lhl} with group size \(2^{M+r}\) gives
\[
 \mathbb E[d_{K'}],\;\mathbb E[\gamma_{K'}]
 \le\frac12\,2^{(M+r-L/2)/2}\le\frac12\,2^{-63M}.
\]
With at most two hiding keys, \(r\le M\), and \(M\ge 306\),
\[
 \mathbb E[\Theta]\le (144Mr2^M+2^{6M+1})\,2^{-63M}\le\delta^8.
\]
Telescoping over at most \(v_0\) globals establishes~\eqref{eq:hiding}. This argument is
purely statistical; no algorithm ever iterates over the \(2^M\) patterns.
\end{proof}

\section{Authentication and the One-Call Information Bound}\label{sec:auth}

An authenticated answer reveals one side of each of several pairs of private points.
Different addresses in a superposition can reveal different sides. The question for
one call is whether a classical output can supply a list that no single address
revealed in full.

We use \(b_H=1\) for proofs and signatures and \(b_H=16M\) for encryption, with
\(h=b_H D\) and \(L_H=16h\). The compression hash \(\mathcal H:\{0,1\}^{L_H}\to\{0,1\}^h\)
concatenates matrix-vector products modulo \(q\) by \(b_H\) independent uniform
\(n\times L_H\) matrices over \(\mathbb Z_q\). For any typed binary string \(a\), append
\(1\,0^{|a|}\) and prepend the minimal number of zero bits so that the padded length is a
multiple of \(h\). Starting from state \(0^h\), update across blocks \(z\in\{0,1\}^h\) by
\(\mathcal H(0^{14h}\Vert\mathrm{state}\Vert z)\) and denote the output by
\(\mathcal H^*(a)\). Because the trailing zero run uniquely encodes \(|a|\), no two
distinct padded streams can be suffixes of one another. Whenever two distinct inputs yield
equal digests, walking backwards until the first differing compression input yields a
basic collision of \(\mathcal H\).

\paragraph{Private collision testing.}
The hash matrices are the uniform tops of decision blocks. The test keeps their
responses private. A basic collision produces a nonzero vector \(a\in\{-1,0,1\}^{L_H}\) with
zero matrix product modulo \(q\). The test checks whether \(|y_j^T a|_q\le L_H t\) holds on every
response block \(j\in\{1,\ldots,b_H\}\), where \(|\cdot|_q\) is circular distance to zero
modulo \(q\). On genuine decision rows, cancellation forces every collision to pass
simultaneously. On uniform responses independent of how \(a\) was selected, any unit
coordinate of \(a\) implies pass probability
\[
 \rho^{b_H},\qquad \rho=\frac{2L_H t+1}{q}<\frac12
\]
by~\eqref{eq:margins}. Hence a binary test indicating that a verified collision was
selected and \emph{failed} this private response check satisfies \(2g(T)\ge\Pr[\text{collision
selected}]\), provided all other data are generated locally with the same marginal and at
most one collision is selected across all keys and outputs. (Section~\ref{sec:enc-header}
constructs a separate clean controlled variant when evaluation matrices are switched
simultaneously.)

\paragraph{One-time hash banks and authentication paths.}
For a bank of \(a_F\) bit positions, sample mutually independent uniform
\(L_H\)-bit preimages \(X_{i,0},X_{i,1}\) (\(1\le i\le a_F\)) and an independent
\(16M\)-bit nonce \(\eta\). Let \(P_F\) list all \(2a_F\) hashes \(\mathcal H(X_{i,b})\)
in fixed position-and-side order. The bank \emph{label} \(F\) consists of its type tag,
its length field if present, \(\eta\), and \(P_F\), with position counts \(a_F=l+h\) for
proofs (raw length \(l\)), \(a_F=\max(1,l)+h\) for signatures (message length \(l\)), and
\(a_F=h\) for encryption (no length field). To certify \(d\in\{0,1\}^{a_F}\), output
\(C_{\rm bank}=(X_{1,d_1},\ldots,X_{a_F,d_{a_F}})\) and verify all \(a_F\) hashes.

For any uniformly sampled private point \(X\in\{0,1\}^{L_H}\) exposed only through its
hash \(\mathcal H(X)\), the expected probability of guessing \(X\) exactly is at most
\[
 \zeta=2^{-15h}\le\delta^8:
\]
at fixed hash matrices, averaging the reciprocal fiber size \(1/|\mathcal F|\) yields the
number of nonempty fibers divided by \(2^{16h}\), and the candidate distribution is
independent of \(X\) given \(\mathcal H(X)\). The same bound applies to subnormalized
classical histories (whose conditional total weight is at most \(1\)); in adaptive
experiments we stop without credit immediately before any direct use of \(X\), avoiding
any conditioning on continued nonuse.

Short keys (proofs and signatures) publish a preimage target \(u_*=\mathcal H(X_*)\) for
an independent uniform \(X_*\in\{0,1\}^{L_H}\), and every key publishes an independent
uniform Merkle root \(R_*\in\{0,1\}^h\). An authentication path \(\mathcal T(F)\) of depth
\(d_*\) (\(d_*=k^2\) on short keys, \(d_*=M\) for encryption) supplies a \((14h-2)\)-bit
leaf salt producing leaf digest
\(\mathcal H(00\Vert\mathcal H^*(\mathsf{label},F)\Vert 0^h\Vert\mathrm{salt})\)
together with \(d_*\) sibling hashes, orientation bits, and \((14h-2)\)-bit salts forming
parents \(\mathcal H(01\Vert\mathrm{left}\Vert\mathrm{right}\Vert\mathrm{salt})\)
ending at \(R_*\).

In security comparisons, preallocate at most \(F_0\le 2^{d_*}\) potential labels per key
at distinct leaves in fixed call/length or sequential order, hashing maximal vacant
subtrees via \(\mathcal H(10\Vert 0^{2h}\Vert\mathrm{salt})\) (including an empty tree)
and materializing only the \(O(1+d_*F_0)\) path and adjacent-vacancy nodes with
independent salts. Before any answer exposes a path, replacing the uniform root \(R_*\) by
the computed root costs at most \(2^{-13h/2}\le\delta^4\) per key by Lemma~\ref{lem:lhl}
applied to the final root salt (since \(\frac12 2^{(h-(14h-2))/2}=2^{-13h/2}\), and the
root's other inputs act as a translation fixed given the hash matrix). Real services build
no tree.

Comparing a claimed path from \(R_*\) downwards against the preallocated tree either
produces a basic hash collision (distinct inputs with equal digest, with domain tags
separating leaves, internal nodes, and vacant subtrees) or identifies a preallocated leaf.
Hence any absent label carrying an accepting path yields either a hash collision or an
unused preallocated label whose certificate yields a collision with a stored point or an
exact guess of an unused private point; the preimage branch \(\mathcal H(X)=u_*\) is
handled by comparing \(X\) with \(X_*\) after halting direct use of \(X_*\).

The next bound averages over the original sampling of the private points, including
their public hashes. Conditioning on the hashes is only an intermediate step: a
particular fiber can be small.

\begin{lemma}[One-call orthogonal-projection bound]\label{lem:one-call}
Condition on all hash matrices, public hashes, and data depending on a collection of \(U\)
private bank positions only through their hashes. Suppose a clean coherent call evaluates
each address using a subset of these private points, followed by an independent
continuation and classical output measurement producing an output block \(o\) that
nominates a nonempty list \(L_o\) of at most \(a\) positions (including sides) and one
guess per position before testing private equality. If no single address in that call uses
all positions in \(L_o\) in its net answer, and the continuation never reads the points in
\(L_o\) directly before selecting \(o\), then the probability (averaged over the private
points) that all guesses in \(L_o\) match is at most \(aU\zeta\).
\end{lemma}

\begin{proof}
We purify each private point \(i\) as the uniform superposition \(|s_i\rangle\) over its hash
fiber \(\mathcal F_i\). Controlling the call in the point basis and tracing out the
private registers at the end reproduces classical sampling exactly. Let
\(P_i=|s_i\rangle\langle s_i|\) and \(Q_i=I-P_i\). Because every input address omits at
least one position in \(L_o\) (which may depend on the address), its net contribution
leaves that position's register in the uniform state \(|s_i\rangle\), which is annihilated
by \(Q_i\). By linearity across addresses, the independent continuation, and projection
onto output block \(o\), the product \(\prod_{i\in L_o}Q_i\) annihilates the block vector
\(|\psi_o\rangle\). Ordering \(L_o\) arbitrarily, the projections
\[
 \Pi_i=P_i\prod_{j<i,\;j\in L_o}Q_j\qquad(i\in L_o)
\]
are mutually orthogonal and sum to \(I-\prod_{i\in L_o}Q_i\), so
\(|\psi_o\rangle=\sum_{i\in L_o}\Pi_i|\psi_o\rangle\). Testing even the single
\(i\)-th guess on \(\Pi_i|\psi_o\rangle\) multiplies its squared norm by
\(1/|\mathcal F_i|\). By Cauchy--Schwarz over the at most \(a\) terms, the squared norm of
the fully matching component in block \(o\) is at most
\[
 a\sum_{i\in L_o}\frac{\|\Pi_i|\psi_o\rangle\|^2}{|\mathcal F_i|}.
\]
Summing over orthogonal output blocks \(o\) first, for each fixed position \(i\) the
projected weights \(\sum_{o:i\in L_o}\|\Pi_i|\psi_o\rangle\|^2\) sum to at most \(1\)
(or at most the reached conditional history weight in adaptive calls, whose sum over
orthogonal histories is at most \(1\)). Only now do we use
\(\mathbb E[1/|\mathcal F_i|]\le\zeta\) over the hashes. Summing over all \(U\)
available positions yields \(aU\zeta\), without ever
enumerating the exponential set of query addresses.
\end{proof}

\section{Coherent Proofs and Randomized Signatures}\label{sec:services}

For zero knowledge we compare the channels seen by the caller. For extraction the
final test has more information: it can recompute a proof on the original tape.
The one-call bound handles this second view without recording the query. Signing
uses the same bound, but shares a proof across messages of a fixed length.

\subsection{Simulation-extractable proof system and coherent oracles}\label{sec:proof-sys}

A proof CRS comprises a short hash key, root \(R_*\), preimage target \(u_*\), a two-key
local proof system \((K,K_w)\), and a main-key token \(Y_*\).
\begin{itemize}
\item \emph{Real setup:} both \(K\) and \(K_w\) are in decoding mode, evaluation matrices
are programmed, and \(Y_*=E_K(0;s_*)\) for a fresh binary seed \(s_*\in\{0,1\}^L\); all
secrets are erased after setup (decoding statements refer to the underlying setup coins).
\item \emph{Simulated setup:} \(K\) is in hiding mode, \(K_w\) is in decoding mode,
evaluation matrices are uniform, and \(Y_*=E_K(1;s_*)\). Simulation retains \((s_*,X_*)\);
extraction retains only the witness decryption row of \(K_w\) and public data.
\end{itemize}
For a raw statement \(x\) of bit length \(l\), generate a fresh proof bank label \(F\) and
a local proof \(\pi\) for the compiled statement
\begin{equation}\label{eq:proof-rel}
 R(x,w')\;\lor\;\Bigl[Y_*=E_K(1;s')\;\land\;s'\in\{0,1\}^L
 \;\land\;\bigl(\mathcal H(X)=u_*\;\lor\;\mathcal T(F)\bigr)\Bigr].
\end{equation}
Primary witness inputs reside on \(K_w\) linked to main copies on \(K\) (set to zero on
the simulated branch); the leaf digest of \(F\) is computed publicly. Output
\[
 \Pi=(F,\pi,C_{\rm bank}),\qquad
 C_{\rm bank}\text{ certifies } x\Vert\mathcal H^*(\mathsf{body},x,F,\pi).
\]
Verification checks syntax, the local proof \(\pi\), and the certificate \(C_{\rm bank}\).
Extraction verifies \(\Pi\), decodes the designated level-zero witness globals under
\(K_w\), verifies bit values and \(R(x,w')\), and outputs \(w'\) or failure. Honest
proving uses the primary witness \(w'\) and simulated proving uses \((s_*,X_*)\) for any
raw string \(x\); both succeed on every tape by Section~\ref{sec:local}. On real setup,
\(Y_*\) decodes to \(0\) whereas any binary opening \(E_K(1;s')\) decodes to \(1\)
by~\eqref{eq:margins}, so on the simultaneous good event of Proposition~\ref{prop:elem-sound}
every accepted proof extracts a valid primary witness for arbitrarily chosen statements.

\paragraph{Elementary proof size.}
A short hash matrix has \(\widetilde O(n)\) rows and columns with polylogarithmic word
width; the token, preimage, and \(k^2\)-step Merkle path compile to \(\widetilde O(n^2)\)
gates by Section~\ref{sec:commit}. Copy chains and level expansion produce
\(\widetilde O(J+n^2)\) globals and checks. Each global takes \(M+r\) bits, each check
takes at most \(M(2r+1)[M+2r+L\lceil\log_2(4V+1)\rceil]\) bits, and the bank adds
\(18h(l+h)+16M\) bits plus tags, giving \(\widetilde O(Jn^2+n^4)\) bits in total. Setup is
independent of the circuit, call bound, and statement lengths.

\paragraph{Coherent oracle semantics and channel comparison.}
Each oracle call carries a classical length capacity \(m\), an optional classical efficient
domain predicate fixed before fresh coins, and an independent fresh bank for each length
\(0,\ldots,m\). At a legal address \(a\), an independent fresh binary matrix for that call
multiplies \((1,a)\) over \(\mathbb F_2\) (with \(a\) canonically padded) to produce the
remaining local coins, truncated in fixed order to the polynomial capacity bound. The
oracle performs a clean XOR of the answer (or failure on illegal addresses), drawing fresh
coins on every invocation (including any subsequent inverse XOR call) and returning no
tape or private flag.
\begin{itemize}
\item \emph{Scheduled coherent qZK:} the address is \((x,w')\). Both real and simulated
oracles check the domain predicate and \(R(x,w')\), and schedule coins from the
\emph{entire} request \((x,w')\); the simulator core receives only \(x\) and its scheduled
coins. This gives a witness-free simulator core with a witness-dependent schedule.
\item \emph{Strong coherent qSE and qSS:} the adversary receives simulated setup and a
simulation oracle on \(x\) alone (including false statements), with private tapes and
domain predicates saved. From a polynomial classical output list, deduplicate exact pairs
\((x,\Pi)\) and retain accepted pairs whose extraction fails. Security fails if there is
\emph{no injection} from the retained pairs into the reached calls such that each pair's
statement was legal at its matched call and its proof equals the exact recomputed answer
on that call's saved affine tape. (Existence of a matching is decidable in polynomial time
via augmenting paths.) A declared singleton domain recovers exact classical freshness,
whereas a full domain reserves legal zero-amplitude addresses as well. Because the qSS
list of false accepted pairs is a subset of the qSE list, failure of qSS matching implies
qSE failure without testing nonmembership.
\end{itemize}

\begin{lemma}[Pairwise-independent channel comparison]\label{lem:channel}
With preparations fixed, if the call's affine coin matrix is never inspected subsequently,
the averaged clean-XOR oracle channel coincides identically with an oracle drawing
independent uniform coins at every address. Consequently, if at every legal address the
single-address output distributions of two oracles have total variation distance at most
\(\xi\), then replacing one oracle call by the other changes the output state by Euclidean
norm at most \(2\sqrt{\xi}\).
\end{lemma}

\begin{proof}
It suffices to examine one block \(|a\rangle\langle a'|\) of the density matrix, leaving
the reference untouched. On that block a clean XOR depends only on the two
answers at \(a\) and \(a'\). Because \((1,a)\) and \((1,a')\) are linearly independent
over \(\mathbb F_2\) whenever \(a\ne a'\), the affine matrix produces independent uniform
coin strings on every pair \((a,a')\) (and uniform coins on diagonal blocks \(a=a'\)), so
the averaged channel matches independent per-address tables identically on arbitrary
entangled reference and target registers. Coupling each address maximally in the
independent-table channel produces expected incoming disagreement mass at most \(\xi\).
Keeping the coupled tables in a common purifying register, we obtain the vector
bound \(2\sqrt{\xi}\) per call by Lemma~\ref{lem:quantum-tools}. For
Proposition~\ref{prop:elem-hiding}, fixing the reused hiding keys first and averaging last
by Cauchy--Schwarz yields total cost at most \(2Q\sqrt{S_{\max}\delta^8}\) across \(Q\)
calls (including inactive padding and presampled trees). The argument identifies
channels, not distributions of saved tables. We never use it for saved-tape matching.
\end{proof}

\begin{proposition}[Coherent qZK, qSE, and qSS accounting]\label{prop:proof-sec}
Let \(F_0=Q(m_{\max}+1)\), \(U=2F_0(m_{\max}+h)\), and let \(c_{\rm out}\) bound classical
output slots.
\begin{enumerate}
\item For adaptive coherent qZK, the signed gap \(\Pr[\mathrm{Real}=1]-\Pr[\mathrm{Sim}=1]\)
equals a linear combination of three decision tests with weights \((-1,-1,+1)\) up to
statistical error at most \(2\delta^8+2Q\sqrt{S_{\max}\delta^8}\).
\item For strong coherent qSE (and hence qSS), the matching-failure probability is bounded
by a linear combination of four decision tests with weights \((+2,+1,+1,+2)\) plus
statistical error at most
\begin{equation}\label{eq:qse-stat}
 8(c_{\rm out}+1)^2(F_0+1)^2(U+m_{\max}+h+1)^2\zeta
 +\delta^4+2Q\sqrt{S_{\max}\delta^8}+(1+U)\zeta+\delta^{16}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part 1 (qZK).} We first remove evaluation programming while both wire secrets
are local. We can then switch both wire keys \((K,K_w)\) to hiding mode on disjoint
blocks. These steps have weights \(-1,-1\), with \(Y_*=E_K(0;s_*)\) formed publicly.
Next we switch \(Y_*\) to \(E_K(1;s'_*)\) and retain \(s'_*\). Since the old seed
\(s_*\) has no other use, replacing \(Y_*\) via
an independent uniform element costs at most \(2\mathbb E[d_K]\le 2\delta^8\). At every
valid request \((x,w')\), both branches of~\eqref{eq:proof-rel} now have valid
assignments. Applying Proposition~\ref{prop:elem-hiding} and Lemma~\ref{lem:channel}
switches from primary witnesses to simulated proofs (the bank certificate is deterministic
postprocessing given the bank) at cost \(2Q\sqrt{S_{\max}\delta^8}\). Finally restore
\(K_w\) to decoding mode while keeping zero witness inputs (weight \(+1\), without using
the switched secret).

\emph{Part 2 (qSE).} Call every bank allocated for any permitted length at any reached
call \emph{used} (even if unvisited). Any qSE failure either exhibits a matching defect
among outputs bearing used labels, or produces an accepting extraction failure with an
absent label.

\emph{Used labels.} The tape matters here. In the original experiment we assign each
used-label output to the first reached call that allocated its label.
\begin{itemize}
\item If any supplied opening differs from the stored preimage, or if an output on a legal
statement has the same digest as the recomputed official body but different bytes, we
obtain a basic hash collision. Selecting at most one verified collision across all outputs
costs \(2g(T_0)\).
\item Otherwise, a mismatch with the official answer occurs only if the statement is
illegal at that call or has a different body digest. Selecting the positions demanded by
the output (ignoring private equality checks): a different length uses none of that bank,
a different statement of the same length omits a raw bit, the same legal statement with a
changed digest requires an opposite digest bit, and an illegal statement has no matching
legal address. Because official bodies depend on bank points only through their hashes,
Lemma~\ref{lem:one-call} applies with the affine matrix fixed (at most \(m_{\max}+h\)
guesses per output and allocation).
\item In the remaining exact-answer case, failure of injectivity means two distinct
outputs charged to one call have distinct statements. Across lengths pick one position
from each bank; at the same length pick opposite sides of a differing raw bit. No single
address uses both, so Lemma~\ref{lem:one-call} applies with list length \(2\).
\end{itemize}
Summing over output slots, pairs of slots, and allocations bounds the last two events by
the first term of~\eqref{eq:qse-stat}.

\emph{Absent labels.} Here the test needs only the used labels, public data, and the
witness decryption row of \(K_w\). It never inspects the affine matrices. We may
therefore install the presampled Merkle root (cost
\(\delta^4\)) and switch simulated proofs from preimage \(X_*\) to path \(\mathcal T(F)\)
via Proposition~\ref{prop:elem-hiding} and Lemma~\ref{lem:channel} (cost
\(2Q\sqrt{S_{\max}\delta^8}\)). Next install a decoding main key \(K\) and programmed
evaluation matrices in two decision tests of weight \(+1\) each, scoring the absent-label
event. At the terminal experiment, generate all secrets locally for a collision check.
Outside the \(\delta^{16}\) bad-setup event of Proposition~\ref{prop:elem-sound}, the
first absent-label extraction failure must satisfy the authorization branch
of~\eqref{eq:proof-rel}, which by Section~\ref{sec:auth} yields either a verified
collision (cost \(2g(T_3)\)), an exact guess of \(X_*\) (now unused anywhere else), or an
exact guess of an unused bank point (total guess cost \((1+U)\zeta\)). Combining the used
and absent events gives computational weights \((+2,+1,+1,+2)\) and~\eqref{eq:qse-stat}.
\end{proof}

\subsection{Stateless randomized signatures}\label{sec:sigs}

In a signature the bank authenticates the message directly. The local proof need
only authorize the bank, so its statement is independent of the message contents.

Each user independently generates a short hash system, preimage target \(u_*=\mathcal
H(X_*)\), uniform root \(R_*\), hiding main key \(K\), and uniform evaluation data,
retaining \(X_*\) as the signing secret. To sign message \(z\) of length \(l\), let
\(z^+=z\) if \(l\ge1\) and \(z^+=0\) if \(l=0\); sample a fresh signature bank label
\(F\), form a local proof \(\pi\) of \(\mathcal H(X)=u_*\lor\mathcal T(F)\) using \(X_*\),
certify \(z^+\Vert\mathcal H^*(\mathsf{sig},F,\pi)\), and output \(\sigma=(F,\pi,C_{\rm
bank})\). Verification checks syntax, length, tags, \(\pi\), and all bank hashes. Every
tape succeeds, and varying the \(16M\)-bit nonce produces at least \(2^{16M}\) distinct
valid signatures per message without public rerandomization.

Given \(N\) public keys, the adversary has adaptive classical disclosure (returning the
actual retained secret \(X_*\)) and coherent signing calls specifying classically the
eligible users and length capacity. For each eligible user and permitted length, the
oracle prepares one fresh \((F,\pi)\) shared across messages and XORs the resulting
signature cleanly on \((u,z)\), returning failure outside the domain (tapes are never
disclosed). We consider three separate games at never-disclosed users:
\begin{itemize}
\item \emph{Strong coherent counting (Q-sEUF-CMA):} retain distinct valid triples
\((u,z,\sigma)\) at never-disclosed users; the adversary wins if no injection maps them
into distinct reached calls containing their respective users. On singleton classical
queries we also consider the exact-log test in Table~\ref{tab:weights}: a valid triple at
a never-disclosed user wins if it is absent from the log of returned triples. Counting
alone need not detect a single fresh triple when a call is available.
\item \emph{Message-level BU and pair-level sBU:} after keys and before signing, sample a
persistent private product blind set of declared density \(\theta\), indexed by \((u,z)\)
in BU and by \((u,z,\sigma)\) in sBU. On blind indices the oracle XORs failure and erases
scratch. The adversary wins by outputting a single valid blind triple at a never-disclosed
user (disclosure excludes the blind set).
\end{itemize}

\paragraph{Polynomial implementation of the persistent blind set.}
For dyadic density, implement the blind set using a uniformly random polynomial of degree
below \(4Q+2\) over a binary field \(\mathbb F_{2^d}\) whose degree \(d\) is the smallest
power of two at least the maximum of canonical index width and fractional precision,
followed by bit projection and thresholding. Construct \(\mathbb F_{2^d}\) recursively from
\(\mathbb F_2\) with trace-one element \(a=1\): at degree \(j\), the absolute trace
\(\sum_{i<j}x^{2^i}\) vanishes on \(x^2+x\), so \(X^2+X+a\) is irreducible; adjoining a
root \(z\) gives a trace-one element \(az\) because the \(2^j\)-power map swaps the two
roots. Arithmetic is polynomial by quadratic recursion and inversion by exponentiation.
Lagrange interpolation makes evaluation on any at most \(4Q+2\) distinct points
\((4Q+2)\)-wise independent. Because each signing call uses one forward and one reverse
lookup plus one final check, every computational-basis amplitude after \(Q\) calls is a
multilinear combination of at most \(2Q+1\) table indicators, so acceptance probabilities
have degree at most \(4Q+2\) in the indicators (including after summing classical
histories). Hence, as in Zhandry's theorem that \(2(2Q+1)\)-wise independent random
polynomials perfectly simulate quantum-accessible random oracles over \(2Q+1\)
queries~\cite{zha12}, the efficient polynomial law matches the full product law identically.
For non-dyadic rational density \(\theta\), round down to \(b+1+16M\) fractional bits
(where \(b\) bounds index bit length); coupling common uniforms over at most \(2^{b+1}\)
indices costs at most \(\delta^{16}\). All decision tests execute the efficient
implementation, while the statistical analysis uses the full product law on the rounded
game.

\begin{proposition}[Signature reduction accounting]\label{prop:sig-sec}
For each of Q-sEUF-CMA, classical exact-log freshness, BU, and sBU, let \(F_{\rm all}\) bound all reserved user-length
preparations and \(U\) bound all their bank positions. The winning probability is bounded
by a linear combination of three decision tests with weights \((+1,+1,+2)\) plus
statistical error at most
\[
 N\delta^4+F_{\rm all}S_{\max}\delta^8+N\delta^{16}+F_{\rm all}^2\delta^{16}
 +(c_{\rm out}+1)(N+U)\zeta+8(c_{\rm out}+1)^2(F_{\rm all}+1)^2(U+1)^2\zeta
 +2\delta^{16}.
\]
\end{proposition}

\begin{proof}
The proof can change even though the secret returned on disclosure must stay fixed.
We install presampled Merkle roots for all \(N\) users (cost \(N\delta^4\)), then switch
each prepared proof \((F,\pi)\) from preimage \(X_*\) to path \(\mathcal T(F)\) by
Proposition~\ref{prop:elem-hiding} (cost \(F_{\rm all}S_{\max}\delta^8\)). Coupling these
classical preparations couples the entire coherent signing oracle, the blind set and
later disclosures. We next switch all \(N\) wire keys to decoding mode, then program
the evaluation matrices. Both decision tests have weight \(+1\) and can score the win
predicate because the disclosed secrets \(X_*\) are local. Bad setups cost
\(N\delta^{16}\); we halt without credit on any nonce collision (cost \(F_{\rm all}^2\delta^{16}\)).

Any winning output at a never-disclosed user with an absent label yields a hash collision
or unused-point guess by decoding and Section~\ref{sec:auth}. For a used label, a modified
proof yields a digest collision or an opposite digest point, and a modified opening yields
a collision with the stored point. Select at most one verified collision across users and
slots by fixed priority (weight \(+2\)). Exact guesses of \(X_*\) or unused bank points
cost at most \((c_{\rm out}+1)(N+U)\zeta\) (stopping before disclosing a candidate
preimage or using a candidate point directly). In particular, a changed digest demands
a side never returned by that preparation, since its proof is fixed across messages.
For the classical exact-log test, a change of message at a used preparation likewise
demands the unreturned side of a raw bit. If neither changes and all openings agree,
the triple is in the log. This proves the same bound for that test.

In the remaining case, every winning output agrees with a reached preparation. For strong
counting, failure of injectivity places two distinct valid outputs on one call, requiring
positions in two distinct banks (if users or lengths differ) or opposite sides of a
differing raw bit (if messages differ); Lemma~\ref{lem:one-call} applies directly. For BU,
we fix the product blind bits. For sBU, up to the nonce stopping time we condition on
each reached preparation. We index its blind bits on actual signatures by preparation
and message. Distinct nonces keep the indices fresh, so conditional on all
private bank points the slice bits remain an independent product law and may be drawn
independently of the private points (completing unqueried indices at termination). On an
exact blind output, the public candidate and slice bit select the output block before
testing private equality; the blind message itself returns failure, every other message in
that bank omits a required raw bit (including the empty message via \(z^+\)), and every
other bank omits all of them. Applying Lemma~\ref{lem:one-call} yields the stated bound
(with the final \(2\delta^{16}\) covering density rounding for BU/sBU when applicable).
\end{proof}

\section{Public-Key Encryption and Four Challenge Interfaces}\label{sec:encryption}

Return to the two bodies under one header. The header authenticates an affine
code; the body is one word of that code. We first hide the code in the header,
without changing how the game treats a replay. What the adversary can learn from
another word under the same header then depends on the challenge interface.

\subsection{Construction and header comparison}\label{sec:enc-header}

Following the two-ciphertext Naor--Yung~\cite{ny90} and simulation-sound Sahai~\cite{sah99}
paradigm, each user independently generates a long hash system (\(b_H=16M\), \(h=16MD\),
\(L_H=16h\)) and uniform root \(R_*\), a hiding one-key local proof system with uniform
evaluation, and two independent scalar commitment slot keys \((K_0,K_1)\). Draw a fair
selector bit \(b\in\{0,1\}\): slot \(b\) is generated in decoding mode and slot \(1-b\) in
hiding mode. The secret key is \((b,v_b)\) (the selector and decoding row of slot \(b\));
the local proof key is separate from both slots.

For native message width \(m\ge1\), set \(d=2^m\), \(s=3m+32M\), \(S_y=2^s\), and
\(b_m=(m+1)s\). To encrypt \(x\in\{0,1\}^m\), draw a uniform binary matrix
\(A_0\in\mathbb F_2^{s\times m}\) and uniform \(a_0\in\mathbb F_2^s\); if
\(\operatorname{rank}(A_0)<m\), replace \(A_0\) by the first \(m\) standard basis
columns. In commitment subscripts \(K_j\) always denotes a slot key, including at
\(j=0\); the data being committed are a separate, fresh code. Encode the resulting
full-rank affine map \(K_0=(A_0,a_0)\) in \(b_m\) bits and
set \(Y_x=A_0x+a_0\in\mathbb F_2^s\). Draw a fresh encryption bank label \(F\) (whose
\(16M\)-bit nonce serves as the unique header nonce), encrypt each bit of \(K_0\) under
both slots as \(C_{j,i}=E_{K_j}((K_0)_i;s_{j,i})\) with independent binary seeds
(\(j\in\{0,1\}\), \(1\le i\le b_m\)), and form a main-key local proof \(\pi\) of
\begin{equation}\label{eq:enc-rel}
 \Bigl[\exists z\in\{0,1\}^{b_m},\;s_{j,i}\in\{0,1\}^L:
 C_{j,i}=E_{K_j}(z_i;s_{j,i})\ \forall j,i\Bigr]\;\lor\;\mathcal T(F),
\end{equation}
using the first branch (computing both full list-comparison flags before the OR and
designating the main globals for \(z\)). Certify
\(\mathcal H^*(\mathsf{header},m,F,C_0,C_1,\pi)\) to obtain \(C_{\rm bank}\), and output
the ciphertext
\[
 (\mathsf H,Y_x),\qquad \mathsf H=(m,F,C_0,C_1,\pi,C_{\rm bank}).
\]
The payload digest covers every header field other than \(C_{\rm bank}\), and exact header
equality includes \(C_{\rm bank}\) at the designated recipient.

Decryption checks syntax (including body length \(s\)), \(C_{\rm bank}\), and \(\pi\),
decodes \(K_0\) from the retained slot \(b\), checks that \(K_0\) encodes a full-rank
binary map of width \(m\), and returns the unique affine inverse \(x\) if \(Y_x\) lies in
its image (failure otherwise). Honest ciphertexts decrypt correctly on every tape
by~\eqref{eq:margins}. Fix uniform tape sizes per width \(m\) by appending \(16M\) fresh
ignored bits (plus one bit if needed) so the raw tape length \(2v_m\) is even with
\(v_m\ge16M\). Given the fixed tape, header recomputation and affine inversion are public,
making
\begin{equation}\label{eq:fixed-iso}
 |x\rangle\longmapsto|\mathsf H,Y_x\rangle
\end{equation}
a clean positive-phase isometry (compute output, uncompute input by inverse, uncompute
scratch) that can equally be implemented from a substituted header and code.

In all encryption games, the adversary receives \(N\) public keys, adaptive measured
disclosure of \((b,v_b)\), classical challenge recipients and widths (a user may never be
both challenged and disclosed in either order), and coherent decryption XOR across
recipients and widths, with \(Q\) bounding individual challenge headers. Stop any
comparison with a common fair terminal bit upon a repeated challenge nonce (cost
\(Q^2\delta^{16}\)); chronological equality tests past entries only, and inactive steps
are padded by identities.

\begin{proposition}[Single-side header comparison]\label{prop:header}
Consider any single scored bit probability in an experiment that uses~\eqref{eq:fixed-iso}
(or its specified variant), depends on each challenge only through its header \(\mathsf H\)
and affine code \(K_0\), handles past exact headers via \(K_0\) and the game rule, and
uses ordinary decryption on all other headers. Let \(T\) bound all decryption uses
(including classical and internal calls) and \(b_{\max}\) bound \(b_m\). Switching to an
endpoint where both challenge slot lists encrypt zero, each challenge code \(K_0\) is
independent of its header \(\mathsf H\), and all off-header decryptions use canonical
proof-global decryption changes the scored probability by \(g(T_1)+g(T_2)-g(T_3)\) plus at
most
\begin{equation}\label{eq:header-bound}
 B_H=Q^2\delta^{16}+N\delta^4+(QS_{\max}+4NQb_{\max})\delta^8
 +2T\bigl(\delta^8+\sqrt{U\zeta+N\delta^8}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
The challenge proof must stop using the slot openings before either list can change.
We preallocate \(Q\) encryption banks per user in local challenge order and install
the corresponding Merkle roots (cost \(N\delta^4\)). Each challenge proof \(\pi\) can
now use a path \(\mathcal T(F)\) with all-zero unused witness inputs (cost \(QS_{\max}\delta^8\) by
Proposition~\ref{prop:elem-hiding}). We replace the uniform slot's encryptions of \(K_0\) by
encryptions of zero (recomputing \(\pi\) and \(C_{\rm bank}\) on the public lists) at cost
\(2NQb_{\max}\delta^8\) by Lemma~\ref{lem:lhl}, since the old seeds have no other use.
Three computational comparisons remain, in the following order:
\begin{enumerate}
\item \emph{Weight \(+1\) (\(g(T_1)\)):} install genuine decoding keys for the uniform
slots and the local proof keys simultaneously via disjoint shifted blocks, keeping
evaluation uniform (retained secrets remain local).
\item \emph{Weight \(+1\) (\(g(T_2)\)):} simultaneously install programmed evaluation and
replace off-header decryption by \emph{canonical decryption}, which performs the same
public checks, decodes \(z\) directly from the proof's level-zero globals, and applies the
same rank and affine-inversion checks without reading any slot secret.
\item \emph{Weight \(-1\) (\(-g(T_3)\)):} because decryption is now canonical and both
slots are genuine, preselect an independent fair index \(j\in\{0,1\}\) per user, use slot
\(j\) for all challenges at that user, and disclose \((1-j,v_{1-j})\) on disclosure.
Nothing before a user's first challenge or disclosure depends on the original selector,
and the two events are mutually exclusive thereafter, so deferring orientation preserves
the exact law even with coherent decryption. Switch slot \(j\) to hiding mode across all
users in one decision test \(-g(T_3)\) (its secret is never used), then replace slot
\(j\)'s challenge encryptions by zero for another \(2NQb_{\max}\delta^8\).
\end{enumerate}

\emph{Why step~2 can change decryption.} The test generates the proof decoding rows
and both slot secrets locally. Where retained and canonical decryption disagree on
a verified off-header ciphertext, it classifies the header from public data and local
records alone. The classifier never reads the private hash responses.
\begin{itemize}
\item If the label \(F\) was previously issued at this user, the header differs from the
issued one in at least one field, yielding either a hash collision (different payload with
equal digest, or changed opening at an index) or an opposite-side point (either colliding
with the stored point or forming an exact guess).
\item If \(F\) was not issued, decode~\eqref{eq:enc-rel}. Outside the \(N\delta^{16}\) bad
setup event, if the common-list branch holds then correctness of both genuine slots forces
retained and canonical decryption to agree identically; hence a disagreement forces
\(\mathcal T(F)\), yielding a verified collision or an exact guess of an unused point
(including future preallocated banks).
\end{itemize}
Embed both the evaluation columns and the long-hash tops in disjoint decision blocks. On
an off-header disagreement, apply canonical decryption if and only if the classifier
returns a verified collision passing the private response check of Section~\ref{sec:auth}
(and retained decryption otherwise), executing this cleanly by XOR and uncomputing
scratch, and output the experiment's final bit as \(T_2\).

The tested execution may already depend on private responses after its first call.
We therefore telescope over the \(T\) decryption calls with increasingly long
\emph{reference prefixes} and a common tested suffix. On uniform input with a
retained-decryption prefix, the state is independent
of the private hash responses, so the expected switching mass at the next call is at most
\(\rho^{16M}\le\delta^{16}\). On genuine input, every verified collision passes
simultaneously; with a canonical-decryption prefix, every bank point is used only through
its hash until its first direct disclosure/certification, so halting before that first
direct use and summing over all \(U\) positions bounds the expected missed-disagreement
mass by \(U\zeta+N\delta^{16}\) (replacing \(\delta^{16}\) by \(\delta^8\) also covers the
compact construction of Section~\ref{sec:compact}). By Lemma~\ref{lem:quantum-tools}, the
two telescoping errors total at most \(2T(\delta^8+\sqrt{U\zeta+N\delta^8})\), leaving
\(g(T_2)\) with no square root of any computational advantage. Summing all terms
proves~\eqref{eq:header-bound}.
\end{proof}

\subsection{Consuming Type-2, classical BZ, and general replay continuation}\label{sec:type2}

The header comparison leaves a fresh code whose header reveals nothing about it.
The useful statistic is the chance that a second body belongs to the code once
one image is known.

In any endpoint of Proposition~\ref{prop:header}, conditioning each challenge code \(K_0\)
to have full rank without fallback costs at most \(Q\max_m d/S_y\) per scored bit (any
nonzero \(x\in\mathbb F_2^m\) is mapped to \(0\) with probability \(1/S_y\)). Conditional on
one image \(Y_x=y\), any distinct message \(x'\ne x\) has image \(Y_{x'}\) uniform on
\(\mathbb F_2^s\setminus\{y\}\) by transitivity of \(\mathrm{GL}_s(\mathbb F_2)\) on
nonzero vectors; hence a fixed other body belongs to the code with probability
\(\lambda=(d-1)/(S_y-1)\).

\paragraph{Type-2 consuming challenges and classical BZ pairs.}
In Type-2 left/right, the challenge consumes both submitted registers, privately traces out
the unselected one, and applies~\eqref{eq:fixed-iso} to the selected one (in real/random
the second register is independent maximally mixed; in a swap both are encrypted on fresh
independent tapes in the chosen order). Ordinary decryption XOR fails on the full union of
past fixed-tape images at their recipients (which equals failure on the entire past
header, since off-image bodies already fail). After Proposition~\ref{prop:header} and
full-rank conditioning, the single-challenge body channel maps diagonal units
\(|x\rangle\langle x|\) to \(I/S_y\) and off-diagonal units \(|x\rangle\langle x'|\) to
\((\mathbf 1\mathbf 1^T-I)/(S_y(S_y-1))\), which has trace norm \(2/S_y\) (eigenvalue
\(1/S_y\) on \(\mathbf 1\) and \(-1/(S_y(S_y-1))\) on \(\mathbf 1^\perp\)). On any
purification \(\sum_x|x\rangle|u_x\rangle\), since \(\sum_x\|u_x\|\le\sqrt d\) and
\(\sum_x\|u_x\|^2=1\), the off-diagonal half trace norm is at most \((d-1)/S_y\).
Replacing each challenge body by independent uniform output with traced-out input (for
each half of a swap with the other as reference) equates the two sides at total cost
\(Q\max_m(d-1)/S_y\) per side.

In classical Boneh--Zhandry (BZ) pairs~\cite[Definition~4.6]{bz} (in its public-key
adaptation), the challenge returns the encryption of the chosen basis message and excludes
only that exact ciphertext at that recipient, decrypting other bodies on that header
normally. In the conditioned endpoint, retain the returned uniform body and replace
decryption on all other bodies at that header by failure: under a replaced prefix,
conditional on the returned body, the expected decryption mass on another codeword of that
header is at most \(\lambda\), so Lemma~\ref{lem:quantum-tools} bounds the replacement
cost per side by \(2QT\max_m\sqrt\lambda\), after which both sides coincide identically.

In the next lemma a fresh code has the full-rank law just derived. All terminal
probabilities and squared norms are averaged over its draw, not bounded separately
for each matrix. Histories that fail a survival test carry zero weight.

\begin{lemma}[Replay continuation estimate]\label{lem:continuation}
Fix a single fresh full-rank affine code \(K_0\) and any classical past prior to its draw,
and purify the continuation (storing classical histories in orthogonal registers, allowing
contractions for survival or terminal scoring). Suppose the immediate post-challenge
state decomposes into orthogonal components indexed by \(x\in\{0,1\}^m\) of norms \(a_x\)
and an optional empty component of norm \(a_\varnothing\), with
\(\sum_x a_x^2+a_\varnothing^2\le 1\), where the \(x\)-th component depends on \(K_0\)
only through \(y=Y_x\), the empty component is independent of \(K_0\), and the norms are
code-independent. Suppose all subsequent access to \(K_0\) occurs in at most \(T\) calls,
and on each component we replace those calls by retained maps depending only on \(y\) (or
none for the empty component) that agree with the original maps off other codewords of
\(K_0\). Put
\[
 e_m=2T\sqrt{2(d+1)\lambda},\qquad g_m=\frac{1+2T}{\sqrt{S_y}}.
\]
Then replacing the original execution by the componentwise retained execution changes the
terminal squared norm by at most \(2e_m+e_m^2\). If, in addition, immediately after the
challenge each nonempty component has uniform-\(y\) mean vector of norm at most
\(a_x/\sqrt{S_y}\), and at every subsequent call the differences between single-body and
empty actions for distinct \(y\) have mutually orthogonal output ranges, then replacing
the scored probability by the mixture of retained-component probabilities changes the
probability by at most
\begin{equation}\label{eq:cont}
 E_m=2e_m+e_m^2+2\sqrt d\,g_m+d\Bigl(g_m^2+\frac2{S_y}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
We first compare terminal vectors, before discarding any cross terms. Under a
modified prefix conditional on \(y=Y_x\), each call has expected squared mass on
other codewords at most \(a_x^2\lambda\) (and at most \(a_\varnothing^2 d/S_y\le
2a_\varnothing^2\lambda\) for the empty component). Telescoping over \(T\) calls via
Lemma~\ref{lem:quantum-tools} and summing norms via \(\sum_x a_x+a_\varnothing\le
\sqrt{d+1}\) bounds the \(L^2\) norm (over \(K_0\)) of the terminal vector difference by
\(e_m\) (note that the sum of component-dependent maps need not itself be a physical
channel). Because the original terminal vector has norm at most \(1\), expanding the
squared norm and applying Cauchy--Schwarz yields cost at most \(2e_m+e_m^2\).

To bound the cross terms we now use range orthogonality. We compare the single-body
terminal map with the empty map, keeping a common empty suffix. At each call, averaging the single-body
minus empty differences over uniform \(y\) on prefix vectors \(v_y\) of norm at most
\(a_x\) gives a mean vector of squared norm at most \(4a_x^2/S_y\) by range orthogonality,
and the common empty suffix is contractive. Hence the norm of the mean terminal vector in
component \(x\) is at most \(g_m a_x\). For distinct \(x\ne x'\), the pair \((Y_x,Y_{x'})\)
is uniform conditional on inequality; coupling to independent uniforms costs at most
\(2a_x a_{x'}/S_y\) in the expected inner product, while independent means contribute at
most \(g_m^2 a_x a_{x'}\). Cross terms with the code-independent empty component
contribute at most \(2a_\varnothing\sum_x g_m a_x\le 2\sqrt d\,g_m\). Summing ordered
pairs using \(\sum_x a_x\le\sqrt d\) gives~\eqref{eq:cont}.
\end{proof}

\subsection{Recorded-XOR challenges (CEV)}\label{sec:cev}

Unlike a consuming challenge, an XOR challenge returns the message register. The
distinction between an empty record and a genuine replay is easiest to see in the
Fourier basis of the target. We extend both conventions of Chevalier, Ebrahimi, and
Vu~\cite[Definition~3 and Fig.~1]{cev} to multiple adaptive challenges across users. The real
challenge retains \(x\) and XORs \((\mathsf H,Y_x)\) onto arbitrary targets, with
unrestricted decryption XOR. Applying binary Hadamards to the body target writes frequency
\(z\in\{0,1\}^s\) with phase \(\chi_z(y)=(-1)^{z\cdot y}\). The recorded-random game
allocates a fresh private empty state \(|E\rangle\) per challenge; setting
\[
 |B_{x,z}\rangle=d^{-1/2}\sum_{u\in\{0,1\}^m}\chi_z(Y_u)|x,u,\mathsf H,Y_u\rangle,
 \qquad \mu_z=d^{-1}\sum_{u\in\{0,1\}^m}\chi_z(Y_u),
\]
the \emph{circuit convention} appends \(|E\rangle\) when \(z=0\) and \(|B_{x,z}\rangle\)
when \(z\ne0\), whereas the \emph{literal involution convention} appends
\[
 \mu_z|E\rangle+|B_{x,z}\rangle-\mu_z|B_{x,0}\rangle
\]
(conjugating the basis swap between \(|E\rangle\) and \(|B_{x,0}\rangle\) by phase
\(\chi_z\), since the overlap is \(\mu_z\)), then undoes the target Hadamards. On a
nonempty record match at the recipient and exact ciphertext, recorded-random decryption
XORs the recorded \(x\) (chronological priority on repeats); on a miss it decrypts
normally. Because record registers act only as controls thereafter, dephasing them in the
final basis leaves all output probabilities unchanged without measuring any incoming
message.

Proposition~\ref{prop:header} applies to both worlds because all challenge actions depend
only on \((\mathsf H,K_0)\). After full-rank conditioning, for every \(z\ne0\), expanding
\(|\mu_z|^2\) over ordered distinct pairs \((u,u')\) (using \(\sum_{y}\chi_z(y)=0\)) gives
\[
 \mathbb E|\mu_z|^2=\frac1d-\frac{d-1}{d(S_y-1)}\le\frac1d,
\]
so the expected squared norm difference between the literal and circuit record states is
\(2\mathbb E|\mu_z|^2\le 2/d\) (and \(0\) at \(z=0\)). By orthogonality across \((x,z)\),
the two conventions differ by at most \(\sqrt{2/d}\) per challenge before any
continuation; hence our quantitative accounting in Section~\ref{sec:loss} enforces
\(m\ge 4M\) specifically for the literal involution convention, whereas the circuit
convention holds for every \(m\ge1\).

We compare one challenge at a time, retaining the other records. In the real world
the \(z=0\) subspace is the empty component. We group all \(z\ne0\) frequencies by
\(x\), preserving interference across \(z\ne0\). Each
nonempty group has uniform-\(y\) mean zero by character orthogonality, and single-body
decryptions returning \(x\) on \((\mathsf H,y)\) have mutually orthogonal change ranges
because the address is preserved. Lemma~\ref{lem:continuation} reduces the real world to
the mixture of the \(z=0\) subspace and the single-body retained \(x\)-groups at cost
\(E_m\). In the circuit recorded world, dephasing the record already separates these
groups, choosing uniform \(u\) inside each nonempty group; applying the single-component
bound of Lemma~\ref{lem:continuation} (at cost \(2e_m+e_m^2\le E_m\)) and discarding \(u\)
yields the identical mixture. Across \(Q\) challenges, the total cost per side is at most
\(Q\max_m E_m\) (plus \(Q\sqrt{2/d}\) for the literal convention at \(m\ge4M\)).

\subsection{Tagged purified challenges (revised BGS equality version)}\label{sec:bgs}

The tag here selects a tape. A valid tagged decryption can reveal that the tape
belongs to a past challenge without measuring the plaintext. We use the equality
test of Benedikt, Gagliardoni, and Struck~\cite[Definition~25 and Figs.~17--19]{bgs-dec},
not the earlier entanglement test~\cite{bgs-oct}. We allow multiple users, widths,
and challenge reservations under a declared permutation-query budget. Each user and width
\(m\) has an independent secret permutation \(\pi_{\rm tag}\) on raw \(2v_m\)-bit tapes,
with classical forward queries and ordinary purified encryptions throughout. Purified
encryption consumes the input via~\eqref{eq:fixed-iso} and returns \(0^m\) and tag
\(\pi_{\rm tag}(r')\). On tagged decryption input \((c,e,t')\), invert \(t'\) to \(r'\),
test whether \(e=0\) and \(c=\mathrm{Enc}(x;r')\) for some \(x\), measure \emph{only} this
validity bit, map valid inputs coherently to \(|x,t'\rangle\), and discard invalid inputs
returning failure. Also provide unrestricted ordinary classical decryption and optionally
coherent decryption XOR with Type-2 full-image exclusion.
\begin{itemize}
\item \emph{Test:} sample a global fair bit \(b'\); on each challenge, encrypt the
submitted register if \(b'=0\), or discard it and encrypt an independent maximally mixed
state if \(b'=1\). On every valid tagged decryption, measure which past challenge tag at
this user and width applies (or the joint complement), without returning the class flag.
Score \(1\) if the final guess equals \(b'\).
\item \emph{Fake:} discard the submitted register and encrypt half of
\(d^{-1/2}\sum_u|u,u\rangle\), retaining the other half. Apply the same challenge-class
measurement on valid tagged decryption; on a challenge-class hit, apply the computational
equality projector \(\sum_u|u,u\rangle\langle u,u|\) against the retained half, aborting
and scoring cheat on equality and continuing with the projected state otherwise. Before
answering any ordinary classical decryption, run the same check against each applicable
past challenge tag in chronological order (discarding answers), answering normally if
still running. On normal termination, score cheat with probability \(1/2\).
\end{itemize}
We bound the one-sided difference \(\Pr[\text{Test wins}]-\Pr[\text{Fake cheats}]\).

\paragraph{Tag permutation specification.}
For a declared polynomial budget \(J_t\) covering classical forward evaluations, ordinary
encryptions, and challenges combined (a parameter of the game, not of the PKE), define
\(\pi_{\rm tag}\) via four independent Luby--Rackoff Feistel rounds~\cite{lr88}
\((l,r')\mapsto(r',l\oplus F(r'))\)
on equal \(v_m\)-bit halves, where each round function \(F\) is an independent random
polynomial of degree below \(J_t+1\) over the binary field of Section~\ref{sec:sigs}
(degree \(\ge v_m\), padded and projected to \(v_m\) bits) XORed with an independently
keyed classical-query PRF mask. For the quantitative loss bound, arbitrary independent
fixed masks suffice (no PRF reduction enters the loss). For qualitative completeness under
the same plain decision-LWE assumption, take the uniform top matrix as a public
parameter. A PRG stretches \(D+8n\lceil\log_2(2t+1)\rceil+M
<8nw\) private bits to the responses of \(8n\) decision rows. The first \(D\) bits
specify the secret. The rest select one dyadic point in the joint error distribution
by successive subdivision of its cumulative intervals. Rounding their endpoints costs
at most \(\delta\) in TV, since there are at most \((2t+1)^{8n}\) intervals. Polynomially
many iterations give two seed lengths. In the GGM tree~\cite{ggm86}, replacing the children of
reached nodes from the root down uses a fresh uniform seed at each replacement;
the public matrix is common and queries are classical. This gives adaptive
classical-query pseudorandomness against quantum tests; replacing the
masks qualitatively yields true random functions for any polynomial budget without
charging any quantum permutation idealization to the quantitative bound.

For any \(j'\le J_t+1\) distinct input-output pairs, the right halves after round~1 are
distinct except with probability at most \(\binom{j'}2 2^{-v_m}\), and symmetrically the
left halves before round~4 are distinct except with probability at most
\(\binom{j'}2 2^{-v_m}\). Conditional on both events, the two independent \((J_t+1)\)-wise
independent middle rounds take the unique prescribed values with probability
\(2^{-2v_m j'}\). Dividing by the uniform permutation probability
\(1/(2^{2v_m})_{\underline{j'}}\) gives ratio at least
\(1-2\binom{j'}2 2^{-v_m}-\binom{j'}2 2^{-2v_m}\), which extends to adaptive transcripts
of classical forward and inverse queries. Summing deficits across independent instances
with \(v_m\ge16M\) bounds the classical-transcript TV from ideal uniform permutations by
\[
 \epsilon_t=3\binom{J_t+1}2\delta^{16}.
\]

\paragraph{Removing raw challenge tapes and survival comparison.}
We record tape/tag pairs from forward queries, ordinary encryptions, and challenges.
We first make tagged decryption reject unseen tags. Under a
restricted prefix, all permutation queries are classical, so hypothetically measuring an
incoming address uses at most one extra classical inverse query; under a uniform
permutation the inverted tape matches a valid \(16M\)-bit header nonce with probability at
most \(2\delta^{16}\) (for \(J_t\le 2^{2v_m-1}\)), plus \(\epsilon_t\) for the Feistel
family. Keeping discarded invalid addresses in a common environment and telescoping via
Lemma~\ref{lem:quantum-tools} costs \(2T\sqrt{2\delta^{16}+\epsilon_t}\). Replace the
remaining classical transcript by uniform permutations for another \(\epsilon_t\). Next
reserve a fresh unused tag per challenge storing only \((\mathsf H,K_0)\), lazily sampling
other tags without replacement using \(16M\) rejection attempts per insertion (exhaustion
cost \(J_t\delta^{16}\)). Because a challenge's \(16M\) ignored tape bits never enter its
reserved validity check, colliding with a challenge tape in either order costs at most
\(\binom{J_t}2\delta^{16}\). Thus removing raw challenge tapes costs at most
\begin{equation}\label{eq:bgs-tape}
 B_t=2T\sqrt{2\delta^{16}+\epsilon_t}+\epsilon_t
 +\Bigl(\binom{J_t}2+J_t\Bigr)\delta^{16}
\end{equation}
per scored bit (with \(\epsilon_t=0\) for an ideal permutation).

Both Test and Fake now satisfy Proposition~\ref{prop:header} (using known tapes on
ordinary entries and \((\mathsf H,K_0)\) on reservations). Apply
Proposition~\ref{prop:header} and full-rank conditioning to both games. In Fake, every
subsequent operation on the retained half of \(d^{-1/2}\sum_u|u,u\rangle\) is diagonal in
the computational basis (including the complement of equality), so tracing it out permits
dephasing it at the start: sample uniform \(u\) and encrypt \(u\).

Define a \emph{hit} as either a valid tagged decryption in a measured challenge class or
an ordinary classical decryption of a codeword on a past challenge header (optional
excluded XOR is never a hit). Upper-bound Test by awarding automatic win at the first hit,
giving \(1-\Pr[\text{survive and guess wrong}]\). Lower-bound Fake by halting at the first
hit, scoring cheat on equality and tossing a fair coin on inequality or survival (which
cannot increase Fake's score). In Test, consider the contraction for survival and wrong
guess on entering state \(\sum_x|x\rangle|u_x\rangle\). We keep the full weight of
this joint event, without dividing by the probability of survival. The vector for \(Y_x=y\) has
uniform-\(y\) mean vector of norm at most \(\|u_x\|/\sqrt{S_y}\) (specifically
\(\|\mathbb E_y v_y\|\le\|u_x\|/\sqrt{S_y}\)), and relative to all-invalid, removing the
single valid address at \(y\) gives mutually orthogonal difference ranges across \(y\)
because the failure environment retains the address (keeping a private copy of the
measured address on ordinary classical decryption). Applying Lemma~\ref{lem:continuation}
reduces Test's survival contraction to one retained uniform body with the submitted
register traced out (independent of \(b'\)) at cost \(Q\max_m E_m\). In Fake, conditioning
on \((u,y=Y_u)\) and applying the single-component bound of Lemma~\ref{lem:continuation}
replaces all other codewords by absence at cost at most \(Q\max_m E_m\), ensuring the
retained body triggers equality on every hit. Both games now share the identical survival
probability \(s_0\), so both bounds coincide at \(1-s_0/2\), establishing the one-sided
comparison.

\section{Finite Resource Accounting and Zero-Additive Loss \texorpdfstring{\(K\le8\)}{K <= 8}}\label{sec:loss}

The absolute weights count slots in a random choice, not executions of the
adversary. Accounting for statistical error costs extra rows of the same decision
instance. We bound those rows before mixing the tests.

Let \(N\ge1\), \(Q\), \(c_{\rm out}\), \(m_{\max}\), \(T\), \(J_t\), \(S_{\max}\), and
\(b_{\max}\) bound respectively users, proof/signing calls or individual challenge
headers, classical output slots, length capacities, all decryption uses (including
classical and internal checks), tag budget, the hiding factor \(S\) of
Proposition~\ref{prop:elem-hiding} across all reached circuits, and \(b_m\) (setting
absent resources to \(0\)). Let \(F_{\rm all}\) count all reserved bank allocations,
\(F_0\) bound them per key, and \(U\) count all their bank positions (both sides):
\(F_0=Q(m_{\max}+1)\), \(U=2F_0(m_{\max}+D)\) for proofs; multiply by \(N\) with
\(\max(1,m_{\max})\) for signatures; and \(F_{\rm all}=NQ\), \(U=2NQh\) for encryption.
Define
\begin{equation}\label{eq:row-budget}
\begin{aligned}
 C_*&=16+N+Q+c_{\rm out}+m_{\max}+T+J_t+S_{\max}+b_{\max}
 +F_{\rm all}+F_0+U+L+16MD,\\
 T_*&=2^{16}C_*^{12},\\
 P&=\max\bigl\{T_*,\;N\bigl(4L+2DM+16M\cdot 16(16MD)\bigr)\bigr\}.
\end{aligned}
\end{equation}
The second term in \(P\) covers all wire and slot keys, evaluation columns, and the
combined long-hash comparison; public digit schedules and local randomness consume no
decision rows.

Writing \(c=C_*\ge16\), we have \(\zeta\le\delta^8\), \(d/S_y\le\delta^{32}\),
\(\lambda\le 2d/S_y\), \(e_m\le 8(1+T)\delta^{16}\), \(\sqrt d\,g_m\le(1+2T)\delta^{16}\),
hence \(E_m\le 256(1+T)^2\delta^{16}\), literal CEV charge \(\le 2\delta^2\) per call
(for \(m\ge4M\)), \(\epsilon_t\le 3(1+J_t)^2\delta^{16}\), \(B_t\le 32(1+T+J_t)^3\delta^8\),
and \(B_H\le b\delta\) with \(b=c^2+c+5c^3+2c(1+2c)\). Summing all statistical terms in
each service yields at most \(c_{\rm stat}\delta\) where
\[
 c_{\rm stat}\le
 \begin{cases}
  8(c+1)^4(3c+1)^2+4c^2+4c+8 & \text{(proofs)},\\
  8(c+1)^6+12(c+1)^3 & \text{(signatures)},\\
  2\bigl[b+32(1+2c)^3+c+256c(1+c)^2+2c+4c^2\bigr] & \text{(encryption)},
 \end{cases}
\]
and bounding \(c+1\le 2c\), \(3c+1\le 4c\) for \(c\ge16\) gives \(c_{\rm stat}\le
2^{16}c^{12}=T_*\) in every experiment.

\paragraph{Short-tree capacity convention.}
The short Merkle trees in qSE and signatures require \(F_0\le 2^{k^2}\), which holds
eventually for every fixed polynomial clock (encryption tree capacity and the half-domain
condition already follow from \(T_*\delta<1\) since \(c<2^{M/12}\) and \(v_m\ge16M\)). For
an every-dimension statement, whenever short-tree overflow occurs with \(T_*\delta<1\),
replace \(T_*\) by \(2^M\) in~\eqref{eq:row-budget} and execute only the payment test
below against the trivial bound \(1\); this exceptional branch occurs at finitely many
dimensions for any fixed polynomial clock (so the asymptotic statement needs no exception,
and the exceptional branch should not be read as a jointly polynomial concrete bound
across arbitrary clock inputs).

\paragraph{Accounting for intermediate statistical error via \(T_{\rm pay}\).}
Define a decision test \(T_{\rm pay}\) on \(T_*\) rows that outputs \(1\) if and only if
some row has an all-zero top \(a=0^n\) and response outside \([-t,t]\bmod q\). Under
genuine LWE, \(\Pr_{\mathrm{LWE}}[T_{\rm pay}=1]=0\). Under uniform responses, each row
triggers independently with probability \(p_0=2^{-D}(1-(2t+1)/q)\ge\delta\)
by~\eqref{eq:margins}. Since \((1-p_0)^{-T_*}\ge 1+T_*p_0\), we obtain
\begin{equation}\label{eq:pay}
 \min(1,T_*\delta)\le 2\bigl(1-(1-p_0)^{T_*}\bigr)=2g(T_{\rm pay}).
\end{equation}
This comparison uses only the exact unconditioned decision law; it does not claim that
intermediate statistical distances vanish.

\begin{table}[htbp]
\centering\small
\caption{Computational comparisons in proof order. The last column includes two positive slots for \(T_{\rm pay}\).}\label{tab:weights}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}L{.20\linewidth}Ycc@{}}
\toprule
Experiment & Tests in order & Signed weights & Slots \\
\midrule
qZK (real minus simulated) & Remove programming; hide both keys; restore witness key & \((-1,-1,+1)\) & \(3+2=5\) \\
Strong qSE and hence qSS & Used-label collision; decode main key; program evaluation; absent-label collision & \((+2,+1,+1,+2)\) & \(6+2=8\) \\
Counting, exact log, BU, sBU & Decode wire keys; program evaluation; test one collision & \((+1,+1,+2)\) & \(4+2=6\) \\
Side~1 minus side~2, including Test minus Fake & On each side: install keys; program and change decryption; hide the challenge slot & \((+1,+1,-1,-1,-1,+1)\) & \(6+2=8\) \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Eight-slot randomized reduction.}
If \(T_*\delta\ge1\), run only \(T_{\rm pay}\) against the trivial bound \(1\). Otherwise,
draw three fair bits \emph{before} starting the adversary to select one of \(8\) equally
likely slots: populate the first \(\le 6\) slots with the raw decision tests of
Table~\ref{tab:weights} repeated with multiplicity equal to their absolute weights
(complementing the output bit on a negative sign), assign two positive slots to
\(T_{\rm pay}\), and fill any remaining slots with constant \(0\). For the opposite
direction of an absolute difference, negate only the raw test signs while keeping both
\(T_{\rm pay}\) slots positive. Each selected test uses one padded \(P\)-row decision
instance and starts the adversary at most once. Conditioning on the chosen slot yields
\[
 8g(\mathcal B)=\sum_i a_i g(T_i)+2g(T_{\rm pay})\ge\text{directed target}
\]
by~\eqref{eq:pay}. Taking both sign directions when bounding an absolute gap completes the
proof of Theorem~\ref{thm:main} for all three elementary profiles, with zero final
additive term and without sign learning, adversary inversion, or auxiliary-state
duplication.

\section{Compact Cubic Construction}\label{sec:compact}

An individual check spends a full challenge vector on one relation. To share that
cost we test a batch at many positions. The predictor no longer knows in advance
which positions will reveal their challenge bits. Recovering them along lines gives
decision modulus
\(q=\Theta(n^3(\log n)^{11})\), complete authenticated proof length
\(\widetilde O(Jn+n^2)\), and signature length \(\widetilde O(n^2+(l+1)n)\) (with last
commitment coordinate \(pq=\Theta(n^4(\log n)^{13})\)). The reductions of
Sections~\ref{sec:auth}--\ref{sec:loss} will not have to change.

\subsection{Parameters, prime arithmetic field, and challenge grid}\label{sec:compact-params}

Two fields play different roles. A prime field carries the arithmetic constraints;
a binary extension field indexes the grid and encodes challenges. We retain
\(k=\max(16,\lceil\log_2 n\rceil)\), \(B=2^k\), \(j=\lceil\log_2 k\rceil\), and
\(t=k^2\) from Section~\ref{sec:params}, and set
\begin{equation}\label{eq:compact-params}
\begin{aligned}
 w&=3k+11j+512,\quad q=2^w,\quad D=nw,\quad M=(n+1)w,\quad\delta=2^{-M},\\
 h_c&=\bigl\lceil\tfrac12\log_2(2^{14}Bw)\bigr\rceil,\quad a=2^{h_c},\quad R=a^2,\\
 X&=2^{64}B\,2^{2j},\quad X<p\le 4X\text{ prime},\quad f=\lceil\log_2 p\rceil,\\
 L&=\up\bigl(256(M+Rf)\bigr),\quad W_0=2^{64+\lceil k/2\rceil+3j},\\
 c_s&=2f+2,\quad W=c_s W_0,\quad A=p(t+1)L,\quad T_0=AW,\\
 H&=16R(2f+1)D,\qquad C_0=(1+h_c)R(2f+1)(M+f)+4.
\end{aligned}
\end{equation}
Any fixed prime \(p\in(X,4X]\) (such as the least by trial division) suffices. Existence
of a prime in \((X,4X]\) is elementary for dyadic \(X\ge 2^{16}\): the product of primes
up to \(X\) is at most \(4^X\) (multiplying \(\binom{2u}u\le 4^u\) over dyadic intervals),
so if no prime existed in \((X,4X]\) then \(\operatorname{lcm}(1,\ldots,4X)\le
4^X(4X)^{2\sqrt X}\); yet \(\binom{4X}{2X}\ge 2^{4X}/(4X+1)\) divides this least common
multiple, contradicting \(2\sqrt X\log_2(4X)+\log_2(4X+1)<2X\) for \(X\ge2^{16}\). (For
\(n=2\), an explicit certified choice is \(p=221\cdot 2^{81}+1\): since
\(3^{(p-1)/2}\equiv -1\pmod p\), every prime divisor \(r\mid p\) has \(2^{81}\mid(r-1)\),
forcing \(r>\sqrt p\).)

Arithmetic takes place in \(\mathbb F_p\) using \(f\)-bit representatives; uniform field
masks and dithers draw the first of \(32M\) fair \(f\)-bit words below \(p\) (defaulting
to \(0\), with exhaustion probability at most \(\delta^{32}\) since \(p>2^{f-1}\)).
Commitments follow~\eqref{eq:commitment} over \(\mathbb Z_q^n\times\mathbb Z_{pq}\) using
\(M+f\) bits (keeping binary seeds for tokens and encryption slots). The challenge code
uses \(\mathbb K=\mathbb F_{2^{h_c}}\), constructed deterministically in polynomial time
by finding the first monic irreducible polynomial of degree \(h_c\) over \(\mathbb F_2\)
via trial division (existence follows because the distinct irreducible factors of
\(X^{2^{h_c}}-X\) have degrees dividing \(h_c\), and all factors of degrees at most
\(\lfloor h_c/2\rfloor\) have total degree strictly below \(2^{h_c}\)).

\begin{lemma}[Compact cubic parameter margins]\label{lem:compact-margins}
For all \(n\ge2\), the parameters~\eqref{eq:compact-params} satisfy \(w\le 80k\),
\(M\le 2^8 Bk\), \(2^{14}Bw\le R<2^{23}Bk\), \(h_c\le f\le 16k\le M\),
\(p\le 2^{68}Bk^2\), \(L<2^{37}Bk^2\), \(p>100(L+R+16D+2)\), \(p<q\),
\(W_0\le 2^{68}\sqrt B k^3\), \(W\le 2^{74}\sqrt B k^4\), \(A\le 2^{106}B^2k^6\),
\(H\le 2^{42}B^2k^3\), \(C_0+16M+2\le 2^{45}B^2k^4\), and
\begin{equation}\label{eq:compact-margins}
\begin{aligned}
 2^{14}T_0 f\sqrt B &\le 2^{198}B^3k^{11}<q,\\
 8M^2Ht^2(C_0+16M+2) &\le 2^{106}B^6k^{13}<q^2,\\
 4(256MD)t+2 &< q.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
We bound the grid size before the seed length, since the latter includes the
cost of describing all positions. Substitution in~\eqref{eq:compact-params}, using
\(j\le k/2\), \(2^j<2k\), \(n\le B\), and power-of-two rounding, gives the stated
envelopes. For the opening radius they give
\(2^{14}T_0 f\sqrt B\le 2^{14}\cdot 2^{106}B^2k^6\cdot 2^{74}\sqrt B
k^4\cdot 16k\cdot\sqrt B=2^{198}B^3k^{11}<2^{512}B^3k^{11}\le q\) and
\(8M^2Ht^2(C_0+16M+2)\le 2^3\cdot 2^{16}B^2k^2\cdot 2^{42}B^2k^3\cdot k^4\cdot
2^{45}B^2k^4=2^{106}B^6k^{13}<2^{1024}B^6k^{22}\le q^2\); the third inequality follows
from \(D\le M\le 2^8 Bk\).
\end{proof}

\subsection{Batched compiler, direct aggregates, and bounded-seed openings}\label{sec:compact-compile}

We compile primary predicates over \(\mathbb F_p\) with \(x^2=x\) enforcing Booleanity.
Expanding each dense matrix product into individual word additions would forfeit
the saving from batching. Instead, for a binary input of length \(s_0\in\{L,16D\}\),
we write the public product one digit row at a time:
\[
 \sum_i a_{bi}x_i+c_b-z_b-2c_{b+1}=0,\qquad c_0=0,
\]
with public coefficient bits \(a_{bi}\), output bits \(z_b\), and carries represented by
\(\max(1,\lceil\log_2(s_0+1)\rceil)\) Boolean bits. Because every permitted carry
combination has magnitude below \(10(s_0+2)<p\), equality in \(\mathbb F_p\) forces exact
integer equality; taking the low bit and dividing by \(2\) proves correctness by
induction. Drop the top carry modulo \(q\); for the last coordinate of a token, compute
the exact integer sum (final carry \(0\)) and perform public long division modulo \(pq\)
using bit comparisons and conditional subtraction (polylogarithmic gates). For the
encryption-side long hash \(\mathcal T(F)\) (\(b_H=16M\), \(L_H=256MD>p\)), a single
digit row over all \(L_H\) inputs would wrap modulo \(p\). Instead, partition each row's
\(L_H\) binary inputs into \(c_H=\lceil L_H/L\rceil=O(n)\) blocks of width at most \(L\),
evaluate each block modulo \(q=2^w\) by the wrap-free \(s_0\le L\) digit-row circuit above
(\(10(L+2)<p\) by Lemma~\ref{lem:compact-margins}), and sum the resulting \(c_H\)
\(w\)-bit residues modulo \(q\) in a fan-in-two binary tree of \(w\)-bit carry-propagate
adders (each bit gate has magnitude at most \(5<p\), dropping the top carry modulo \(q\)).
This adds \(O(\lceil L_H/L\rceil w)=\widetilde O(n)\) Boolean variables and linear
constraints per output row, strictly within the existing encryption-relation gate budget
for \(\mathcal T(F)\), while proofs and signatures use \(b_H=1\) (\(L_H=16D\)) directly.

The constraints fall into base blocks evaluated at the \(R\) distinct field points
\(1,\ldots,R\in\mathbb F_p\) (later identified with \(\mathbb K^2\)):
\begin{itemize}
\item \emph{Linear blocks:} batch \(b\le B\) affine zero rows \(l_0,\ldots,l_{b-1}\) on at
most \(B\) variables of one key into the position-\(i\) form \(\sum_{j=0}^{b-1}i^j l_j\).
\item \emph{Link blocks:} batch at most \(B\) cross-key equality pairs by the analogous
power sums on both keys.
\item \emph{Product blocks:} batch \(1\le b\le B\) main-key products \(x_jy_j=z_j\) by
interpolating degree-\(<b\) polynomials \(X_1,X_2,Z\) at \(1,\ldots,b\), setting
\(P_b(T)=\prod_{j=1}^b(T-j)\), introducing \(b\) main-key quotient coefficients defining
degree-\(<b\) polynomial \(D_b\), and testing \(X_1(i)X_2(i)=Z(i)+P_b(i)D_b(i)\) at
position \(i\). (Honestly \(D_b=(X_1X_2-Z)/P_b\).)
\end{itemize}
Split dense matrix products into row strips and input chunks of size at most \(B/4\) each
(one partial-sum variable per row per chunk), reassembling partial sums and carries by
fan-in-two operations; group ordinary linear equations in lots of at most \(B/4\), and
chain variable copies across incident blocks in lots of at most \(B/2\) pairs so every
variable participates in at most \(3\) base blocks (quotient variables need no copies).
For \(J\) primary predicates and the authorization clause of~\eqref{eq:proof-rel}, this
gives \(\widetilde O(J+n)\) base variables and \(\widetilde O(1+J/n)\) base blocks.

For each variable \(x_j\), commit to its \(f\) binary levels \(U_{j,l}=E(2^l x_j;s_{j,l})\)
where each global seed \(s_{j,l}\in\{-1,0,1\}^L\) is an independent \emph{difference of
two binary seeds}. For any affine form \(c+\sum_j a_j x_j\) at level \(l\), add
\(E(2^lc;0)\) and every global \(U_{j,b}\) such that bit \(b\) of \(2^l a_j\bmod p\) is
\(1\); linear, link, and third-product forms use level \(0\) only, while the first two
product forms use all \(f\) levels directly from globals.

Publish one independent fair binary auxiliary matrix \(V_{\rm aux}\in\{0,1\}^{R\times 4B}\)
per local key set. For each base block and each key occurring in it, group all its
distinct variables on that key (zero-padded to \(4B\)), attaching for each level \(l\) a
validity block on \(\sum_j (V_{\rm aux})_{ij}U_{j,l}\) and for each consecutive pair a
doubling zero-block on \(\sum_j (V_{\rm aux})_{ij}(U_{j,l+1}-2U_{j,l})\). Every global now
belongs to at most \(3(1+1+2)=12\) blocks. Write \(v_0,b_0\) for total globals and blocks.

\paragraph{Explicit \(\ell_1\) seed cap and smooth triangular masks.}
Before forming commitments, compute the integer seed sum of every aggregate listed above.
If \emph{any} aggregate seed has \(\ell_1\) norm exceeding \(LW\), replace \emph{all
global seeds} by \(0\) before forming commitments (still consuming all allotted tape bits,
leaving symbols unchanged; do not apply to tokens or encryption slot lists). Before this
cap, every aggregate seed coordinate is a linear combination of independent symmetric
\(\{-1,0,1\}\) random variables with squared coefficient sum at most \(32Bf\) (direct
forms: \(\le 4Bf\); validity: \(\le 4B\); doubling: \(\le 4B(1+4)\)). Applying
Lemma~\ref{lem:azuma} (or the same sub-Gaussian moment bound with
\(\lambda=1/\sqrt{32Bf}\)) gives \(\mathbb E[e^{\lambda|Z|}]\le 2e^{1/2}\), so
independence across \(L\) coordinates and \(W\ge 8\sqrt{32Bf}\) yield
\[
 \Pr[\|s\|_1>LW]\le (2e^{1/2-8})^L\le 2^{-8L}.
\]
Hence at an honest endpoint, comparing capped and uncapped sampling costs at most
\(b_0 R(2f+1)2^{-8L}\).

Each of the \(R\) positions receives \(h_c\) repetitions of Section~\ref{sec:openings}
with \(f\) product levels. Every mask (including the last product mask) draws each
coordinate as the sum of \(c_s=2f+2\) independent differences of two uniforms in
\(\{0,\ldots,W_0-1\}\), whose full support is \([-c_s(W_0-1),c_s(W_0-1)]\). Bit-\(0\)
openings verify this support box; bit-\(1\) openings verify \(\|s\|_1\le 2LW\) (and
\(\|s\|_1\le 4fLW\) for the last product response), encoding signed coordinates relative
to this bound with fixed padded widths. Because honest ordinary bit-\(1\) seeds satisfy
\(\|s\|_1\le 2LW\) and honest last product seeds satisfy \(\|s\|_1\le (2+2f)LW\le 4fLW\),
every-tape completeness holds unconditionally, including on the zero-seed fallback branch.

For any opening, the displacement bound is \(p(t+1)\|s\|_1\). Predict bit \(0\) at a
repetition if every mask decodes within \(T_0=AW\) of its center and all zero-symbol rules
hold. An accepting bit-\(0\) forces prediction \(0\). An accepting bit-\(1\) with
prediction \(0\) forces the aggregate conditions:
\begin{itemize}
\item Validity lies within \(3T_0\) of a center; linear and doubling aggregates lie within
\(3T_0\) of \(0\bmod pq\); both link sides decode within \(3T_0\) of matching symbols.
\item Product input levels lie within \(3T_0\) of centers scaling level \(0\) by \(2^l\),
and the third form decodes to the product of the two level-\(0\) inputs within
\((4f+1+2f)T_0\le 7fT_0\) by~\eqref{eq:prod-open}.
\end{itemize}
All radii lie below \(q/2\) by~\eqref{eq:compact-margins}. Call a position \emph{bad} if
any required aggregate condition fails; in an accepting block, every challenge bit at a
bad position must match its prediction.

\subsection{Simultaneous aggregate control and line recovery}\label{sec:compact-sound}

A block with few bad positions must decode correctly. A block with many bad
positions supplies enough predictions to recover the whole challenge. The first
assertion must hold even for aggregates chosen after the public matrix is known.

\begin{lemma}[Simultaneous aggregate spreading]\label{lem:vaux}
With probability at least \(1-\delta^{16}\) over \(V_{\rm aux}\in\{0,1\}^{R\times 4B}\),
simultaneously for every vector of length \(4B\):
\begin{enumerate}
\item modulo \(q\), any vector of centered Euclidean norm greater than \(256T_0\) has at
least \(R/8\) row sums of circular distance greater than \(3T_0\) from \(0\);
\item modulo \(pq\), any vector having a coordinate of circular distance greater than
\(6T_0\) from \(0\) has at least \(R/8\) row sums of circular distance greater than
\(3T_0\) from \(0\).
\end{enumerate}
\end{lemma}

\begin{proof}
There are two ways a vector can be large. If any coordinate exceeds \(6T_0\) in
circular distance for either modulus, the two possible sums with all other entries
fixed cannot both lie in the allowed arc. This gives probability at least \(1/2\)
of exceeding the threshold. Otherwise in
case~1, let \(z_j\) be centered representatives (\(|z_j|\le 6T_0\)) and set
\(h_0=\lfloor q/(128T_0)\rfloor\ge q/(256T_0)\). For a random binary row sum \(S_0\),
using \(|h_0 z_j/q|\le 6/128\) and \(\cos(\pi u)\le 1-2u^2\) on \([-1/2,1/2]\),
\[
 \bigl|\mathbb E[e^{2\pi\mathrm i h_0 S_0/q}]\bigr|
 =\prod_j|\cos(\pi h_0 z_j/q)|
 \le e^{-2h_0^2\|z\|^2/q^2}<e^{-2}.
\]
When \(|S_0|_q\le 3T_0\), the real part is at least \(\cos(6\pi/128)>9/10\) (and always at
least \(-1\)), forcing \(\Pr[|S_0|_q>3T_0]>1/4\). For \(R\) independent rows, the log
moment generating function of a centered Bernoulli is at most \(v^2/8\), so Chernoff's
bound at \(v=-1/2\) bounds the probability of fewer than \(R/8\) exceeding rows by
\(\exp(-R/32)\). Taking a union bound over all vectors (at most \(2^{8Bw}\) modulo \(pq\),
since \(p<q\)) gives failure probability at most \(2^{1+8Bw-R/32}\le\delta^{16}\) since
\(R\ge 2^{14}Bw\).
\end{proof}

Suppose every block has fewer than \(R/8\) bad positions on the good event of
Lemma~\ref{lem:vaux}. Then in every variable group and level, validity implies that the
centered error vector modulo \(q\) has Euclidean norm at most \(256T_0\), and doubling
implies that every individual residual difference \(U_{j,l+1}-2U_{j,l}\) lies within
\(6T_0\) of \(0\bmod pq\); subtracting individual errors costs at most \(768T_0\), and
since \((768+6)T_0<q\), all decoded centers double faithfully. Consequently, any direct
affine form (whose binary coefficient vector at each level has Euclidean norm at most
\(2\sqrt B\)) has total displacement from the form on decoded level-\(0\) variables at
most \(512f\sqrt B\,T_0<q/2\) by~\eqref{eq:compact-margins}, uniformly for arbitrary
choices of the forms. If any linear, link, or product constraint fails on the decoded
assignment, the tested polynomial is nonzero of degree at most \(2B-1\), hence vanishes at
fewer than \(2B\) points and produces at least \(R-2B\ge R/8\) bad positions, a
contradiction.

\paragraph{Line recovery on \(\mathbb K^2\) and simultaneous soundness.}
Let \(m_0=a/64\), so the small square of the first \(m_0\) elements of \(\mathbb K\) in
each coordinate has \(m_0^2=R/4096\ge M\) points. Encode a challenge string
\(c\in\{0,1\}^M\) by placing its bits on the first \(M\) points of the small square
(zeros on the rest) and taking the unique bivariate tensor-Lagrange interpolant \(P_c\) of
individual degree below \(m_0\); the block's \(R\) position challenges (each \(h_c\) bits)
are the evaluations of \(P_c\) on all of \(\mathbb K^2\) in lexicographic order.

For each target point \(P\) among the first \(M\) small-square positions, the hidden
branching program searches the \(a+1\) punctured lines through \(P\),
\[
 P+t'(1,s')\quad(s'\in\mathbb K),\qquad P+t'(0,1)\qquad(t'\in\mathbb K\setminus\{0\}),
\]
which partition \(\mathbb K^2\setminus\{P\}\). The program selects the first line containing at least
\(d_c=2m_0-1\) bad positions off \(P\). Whenever at least \(R/8\) positions are bad, such
a line exists because \(1+(a+1)(d_c-1)<R/8\) (since \(d_c-1\le a/32\) and \(a\ge128\)).
The program outputs \(0\) if none exists. Otherwise it uses the first \(d_c\) bad positions on the chosen
line, interprets their \(h_c\) predicted bits as elements of \(\mathbb K\), evaluates their
degree-\(<d_c\) univariate interpolant at \(t'=0\), and outputs the indicator that the
result equals \(1\in\mathbb K\). Since restricting \(P_c\) to any line has degree at most
\(2(m_0-1)=d_c-1\), in any accepting block with at least \(R/8\) bad positions, all \(M\)
target challenge bits are recovered exactly (different targets may use different lines).

Scanning all \(a+1\) punctured lines to identify the chosen direction takes at most
\(R-1\) bad-position checks. On the chosen line, for each of the at most \(a-1\)
points, assembling its \(h_c\) predictions and rescanning the line to multiply
\((-v)/(u-v)\) takes at most \(1+h_c+a-1\) scans. Total commitment-list scans per target
are bounded by
\[
 (a+1)(a-1)+(a-1)(1+h_c+a-1)\le 16R
\]
(since \(h_c\le a\)), each requiring at most \((2f+1)D\) secret reads and a constant
number of field elements and counters. Thus the branching program has polynomial width and at most \(H=16R(2f+1)D\) read
layers per output. Applying Section~\ref{sec:digits} with this \(H\) and input-size bound
\(C_0=(1+h_c)R(2f+1)(M+f)+4\), Lemma~\ref{lem:compact-margins} yields simultaneous
soundness failure probability at most \(\delta^{16}\) for the digit schedule, hence at
most \(2\delta^{16}\le\delta^8\) combined with Lemma~\ref{lem:vaux}.

\subsection{Hiding with translated triangular masks and service substitution}\label{sec:compact-hiding}

The elementary proof used the common part of two flat boxes. Here we compare
translated triangular laws by their affinity. What matters is how much one bit
reveals through all its incident blocks together.

\begin{proposition}[Compact statistical assignment hiding]\label{prop:compact-hiding}
Under the hiding-key hypotheses of Proposition~\ref{prop:elem-hiding}, the compact local
proof satisfies~\eqref{eq:hiding} with \(S=100(1+v_0+b_0)(1+Rf^2+L)\) and
\(\mathbb E[\Theta]\le\delta^8\).
\end{proposition}

\begin{proof}
We start with uncapped globals and ideal uniform \(\mathbb F_p\) symbols. We encode
signed responses canonically, mapping out-of-range values to failure, and charge
capping and finite sampling only at the honest endpoints. The reference measure
for each block sums over \(2^{Rh_c}\) patterns as in
Proposition~\ref{prop:elem-hiding}. Because the first positive uniform summand of \(W_0\)
elements in every triangular mask has an independent fair low bit, replacing any mask
commitment on a hiding key \(K'\) by uniform still costs at most \(d_{K'}\). The block
mass discrepancy is at most \(a_0=3Rf^2 2^{Rh_c}\sum_{K'}d_{K'}\); normalizing each block
and unnormalizing at most \(12\) incident blocks costs at most \(16a_0\) when
\(a_0\le 1/48\) (as \((1+a_0)^{12}-1\le 12a_0/(1-12a_0)\)).

When changing one global's symbol, fix its negative binary seed constituent and resample
only its positive binary constituent \(s\in\{0,1\}^L\) (fixing all other seeds). Every
incident observation containing \(s\) has the form
\(\lambda s+\text{fixed}+\sum_{i=1}^{c_s}Z_i\), where \(|\lambda|\le 1+2f<c_s\) and each
\(Z_i\) has independent coordinates distributed as a difference of two uniforms on
\(\{0,\ldots,W_0-1\}\) (triangular mass \((W_0-|u|)_+/W_0^2\)). Across all at most
\(12Rh_c(2f+1)\) observations, a single \emph{common channel} outputs
\(N_s=12Rh_c(2f+1)c_s\) independent unit translates \(s+Z_i\) per vector; each
observation consumes a disjoint batch of \(c_s\) summands using \(|\lambda|\) signed
translates and \(c_s-|\lambda|\) fresh untranslated \(Z_i\), independently of the public
matrix given \(s\).

For a single triangular coordinate, the affinity \(\mathcal A(P,Q)=\sum_u\sqrt{P(u)Q(u)}\)
between \(Z_i\) and \(Z_i+1\) satisfies
\[
 1-\mathcal A=\frac1{W_0^2}\sum_{i=1}^{W_0}(\sqrt i-\sqrt{i-1})^2
 \le\frac{1+\log_2 W_0}{W_0^2},
\]
since \((\sqrt i-\sqrt{i-1})^2\le 1/i\) and dyadic grouping bounds the harmonic sum by
\(1+\log_2 W_0\). By tensorization of affinities and \(\TV\le\sqrt{2(1-\mathcal A)}\),
the single-bit observation TV in the common channel is at most
\[
 \sqrt{\frac{2N_s(1+\log_2 W_0)}{W_0^2}}\le\frac14
\]
(as \(N_s\le 2^{43}Bk^4\), \(1+\log_2 W_0\le 16k\), and \(W_0^2\ge 2^{128}Bk^6\)). For a
fair bit with posterior \(b\), \(\mathbb E|2b-1|\le 1/4\) yields expected posterior
collision probability \(\mathbb E[(1+(2b-1)^2)/2]\le 5/8\), hence \((5/8)^L\le 2^{-L/2}\)
across \(L\) coordinates. Defining \(\gamma_{K'}\) for the common channel and positive
binary constituent, Lemma~\ref{lem:lhl} gives
\(\mathbb E[d_{K'}],\mathbb E[\gamma_{K'}]\le\frac12 2^{(M+f-L/2)/2}\), so the
ideal-endpoint per-global cost \(\Theta_0=\min\{1,48a_0+2^{12Rh_c+1}\sum_{K'}\gamma_{K'}\}\)
satisfies
\[
 \mathbb E[\Theta_0]\le(144Rf^2+2)\,2^{12Rh_c+(M+f)/2-L/4}\le\delta^{32}
\]
because \(L\ge 256(M+Rf)\). At fixed keys, finite mask symbol sampling
(\(\le 4b_0Rh_c\delta^{32}\)) and \(\ell_1\) seed capping
(\(\le 2b_0R(2f+1)2^{-8L}\)) at both endpoints fit in the stated factor \(S\) with
\(\Theta=\min\{1,\Theta_0+\delta^{32}\}\). Finite dither sampling changes the law of
the keys, not this fixed-key comparison. Coupling the at most \(2L\) dithers to
uniform ones therefore gives \(\mathbb E[\Theta]\le(2+2L)\delta^{32}\le\delta^8\)
under the actual key law. The same coupling applies to the bounded fixed-key
distances for tokens and slots.
\end{proof}

\paragraph{Substitution into services and compact communication lengths.}
Compiling~\eqref{eq:proof-rel}, the signature authorization relation, and~\eqref{eq:enc-rel}
via Section~\ref{sec:compact-compile} (using the blocked binary-tree modular reduction
for the encryption-side long hash \(\mathcal T(F)\)) preserves level-zero witness extraction,
token separation, genuine slot decryption, and the hash comparison of Section~\ref{sec:auth} by
Lemma~\ref{lem:compact-margins}. Neither \(V_{\rm aux}\), the grid, nor the digit schedule
consumes decision rows; the soundness allowance moves from \(\delta^{16}\) to at most
\(\delta^8\), already accommodated by~\eqref{eq:header-bound} and the majorants of
Section~\ref{sec:loss}. Thus Theorem~\ref{thm:main} holds verbatim with \(K\le 8\) and
zero final additive error. Each aggregate response coordinate uses at most
\(\lceil\log_2(8fLW+1)\rceil\) bits, so a complete local proof takes at most
\[
 v_0(M+f)+b_0Rh_c(2f+1)\bigl[M+2f+L\lceil\log_2(8fLW+1)\rceil\bigr]
 =\widetilde O(Jn+n^2)
\]
bits (as \(R,M,L=\widetilde O(n)\), \(f,h_c=O(\log n)\), \(v_0=\widetilde O(J+n)\), and
\(b_0=\widetilde O(1+J/n)\)), including the short hash bank. Signatures compile only the
authorization clause (\(\widetilde O(n)\) variables and \(\widetilde O(1)\) blocks) plus
the message bank, totaling \(\widetilde O(n^2+(l+1)n)\) bits. The reusable public digit
schedule takes \(M^2H=\widetilde O(n^4)\) bits and is part of setup rather than proof
length.

\section{Structural Modulus Lower Bounds}\label{sec:obstruction}

Which costs would persist if we changed the parameter choices in the upper bounds?
For flat boxes the same width that hides a seed also determines the worst opening.
For smooth masks a second cost comes from decoding many variables at once.

\subsection{Scope, notation, and joint structural classes}\label{sec:obs-scope}

All lower bounds in this section are \emph{structural}: they constrain explicit local
mathematical interfaces inside a construction or security proof at shared dimension \(n\)
and dyadic decision modulus \(q=2^w\), without assessing the hardness of any decision
assumption or claiming universal optimality across arbitrary cryptographic paradigms.
Write \(a\gtrsim_{\log} b\) if \(a\ge b/P(n)\) eventually for some fixed polylogarithm
\(P\). A three-service suite belongs to a structural class if at least one required module
in a proof, signing, or encryption experiment realizes that interface marginally (even
after a decision switch, and alongside independent services, coherent wrappers, or common
auxiliary inputs). Table~\ref{tab:classes} summarizes the four classes proved below;
Classes~O and~T capture the outer parity-lift and twin-slot translated-noise interfaces
from standalone lattice signature and encryption architectures~\cite{peng-wu-sig,peng-wu-cca},
while Classes~F and~G directly capture the elementary and compact local systems of
Sections~\ref{sec:local} and~\ref{sec:compact}.

\begin{table}[htbp]
\centering\small
\caption{Summary of the four structural lower-bound classes.}\label{tab:classes}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}L{.10\linewidth}YL{.34\linewidth}@{}}
\toprule
Class & Essential local interface requirement & Necessary decision modulus \\
\midrule
F (\S\ref{sec:class-f}) & Hidden binary globals, \(R\) repeated translated flat boxes, simultaneous zero-mask prediction & \(\Omega(p\sqrt t\,R(M+\log_2 p-1))\) typical keys; \(\Omega(pt\,R(M+\log_2 p-1))\) every key \\
O (\S\ref{sec:class-o}) & Read-once outer parity lift with fresh difference masks, full weighted integer ball, fiberwise reserved scalar (\(t_s=n^2\)) & \(\Omega(n^3\sqrt w)\) \\
T (\S\ref{sec:class-t}) & Rowwise twin-slot evaluation with statistical translated-noise overlap & \(q\gtrsim_{\log} n^{5/2}\sqrt{T_e}\) \\
G (\S\ref{sec:class-g}) & Binary levels, bounded translated masks, uniform affine decoding implication over \(B\) variables & \(\Omega\bigl(ptM\sqrt{RB/\ln(4R)}\bigr)\) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Class F: Lower bound for elementary flat-box openings}\label{sec:class-f}

Consider the constant challenge that asks for every difference. Each answer can
exclude possible seeds by an endpoint of its box. We quantify the overlap that
remains for dyadic \(p\ge2\), \(M=(n+1)w\), \(q\ge 4(t+1)\), \(t\ge1\), and scalar commitment
group \(\mathbb Z_q^n\times\mathbb Z_{pq}\) of order \(N_0=2^M p\). A global on binary
seed \(s\in\{0,1\}^L\) is \(C's+(0,qx)\), with independent uniform columns in hiding mode
and residual \(qx+(pe+\beta)^T s\bmod pq\) in decoding mode, where
\(e_i\sim\mathrm{Binomial}(2t,1/2)-t\) and \(0\le\beta_i<p\). Require:
\begin{enumerate}
\item \emph{Hiding overlap:} changing \(x\in\{0,1\}\) in a validity check under the
constant all-ones challenge leaves overlap \(1-\TV\ge 1/2\) between the joint laws of the
hiding key, global, and \(R\) displayed seeds \(s-u_j\), where \(u_j\) are independent
uniform masks on a product of integer intervals of common width \(W\ge2\) (independent of
\(s\) and \(C'\)).
\item \emph{Zero-mask acceptance:} in decoding mode, every \(u\) in the full product box
has \((pe+\beta)^T u\bmod pq\in[-q/2,q/2)\bmod pq\), holding either on a \(1-o(1)\)
fraction of keys (\emph{typical keys}) or for \emph{every key}.
\end{enumerate}

\begin{theorem}[Class F structural bound]\label{thm:class-f}
Every system satisfying the Class~F interface obeys
\begin{equation}\label{eq:f-every}
 q>\frac14 pt\,R(M+\log_2 p-1)
\end{equation}
under every-key correctness, and \(q=\Omega(p\sqrt t\,R(M+\log_2 p-1))\) under
typical-key correctness.
\end{theorem}

\begin{proof}
Let \(\omega=(1-1/W)^R\). Flipping one coordinate of \(s\) shifts its \(R\) displayed
boxes, leaving intersection fraction \(\omega\) per coordinate; thus given \(s\), a
candidate \(s'\) at Hamming distance \(h'\) is compatible with the observed displayed
seeds with probability \(\omega^{h'}\). Consistency with both \(x=0\) and \(x=1\) on the
same hiding global requires some compatible \(s'\ne s\) satisfying \(C'(s-s')=(0,q)\). For
each fixed \(s'\ne s\), some coordinate differs by \(\pm1\) (a unit), so this equality has
probability \(1/N_0\) over \(C'\). Since overlap is at most the probability of lying in
the opposite support and projecting cannot decrease overlap, a first-moment bound yields
\begin{equation}\label{eq:f1}
 \frac12\le\frac{(1+\omega)^L-1}{2^M p}.
\end{equation}
Using \(\log_2(1+\omega)\le 2\omega\) and \(\omega\le e^{-R/W}\le W/R\),~\eqref{eq:f1}
implies
\begin{equation}\label{eq:f2}
 LW\ge\frac12 R(M+\log_2 p-1).
\end{equation}

Next write \(a_i=pe_i+\beta_i\). Moving between adjacent integer points in the box shifts
the lifted integer residual by at most \(p(t+1)<(p-1)q\), whereas distinct lifted zero
cells \([-q/2,q/2)+jpq\) are separated by at least \((p-1)q\). Because the box is
connected by unit steps, all box residuals must lie in a single lifted cell; varying each
coordinate independently between box endpoints gives exact span \((W-1)\sum_i|a_i|\), so
\begin{equation}\label{eq:f3}
 q>(W-1)\sum_{i=1}^L |pe_i+\beta_i|.
\end{equation}
Choosing the legal extreme support point \(e_i=t\) for all \(i\) combines~\eqref{eq:f2}
and~\eqref{eq:f3} into~\eqref{eq:f-every}. For typical keys, \(e_i\) has second moment
\(t/2\) and fourth moment \((3t^2-t)/4\), so Cauchy--Schwarz and symmetry yield
\(\Pr[e_i\ge\sqrt t/2]\ge 1/24\); by Chebyshev's inequality, with probability at least
\(1-576/L\) (where \(L\ge M+\log_2 p-1\to\infty\) by~\eqref{eq:f1}), at least \(L/48\)
coordinates satisfy \(e_i\ge\sqrt t/2\), giving \(\sum_i|a_i|\ge p\sqrt t\,L/96\) and the
typical-key bound.
\end{proof}

Applying Theorem~\ref{thm:class-f} to the elementary construction of
Section~\ref{sec:local} (where \(R=M\), \(t=k^2\), \(w=\Theta(\log n)\), and hiding in
Proposition~\ref{prop:elem-hiding} holds uniformly for the constant all-ones challenge on
a single free Boolean bit) gives \(q=\Omega(n^3(\log n)^4)\) for full words
(\(p=2^k\)) and \(q=\Omega(n^{5/2}(\log n)^4)\) for half words
(\(p=2^{\lceil k/2\rceil}\)). Indeed, the every-key bound contributes two logarithms
from \(t\) and two from \(RM\). An alphabet smaller by a polylogarithmic factor would
lose that same factor in~\eqref{eq:f-every}. The two named profiles match the upper
exponents up to two powers of \(\log n\); for bit-only \(p=2\) no match is asserted.

\subsection{Class O: Outer parity lift and fiberwise reserved scalar}\label{sec:class-o}

Here the two constraints come from different parts of the interface. A parity
input forces a large lift. The full ball then contains coefficients for which
the reserved scalar would be nearly uniform if the modulus were too small.

Let \(q=2^w>2n^2\) be polynomial, \(g=nw\), \(a=10g\), \(G=I_n\otimes(1,2,\ldots,2^{w-1})\),
and \(A\in\mathbb Z_q^{n\times a}\) uniform. For each outer secret bit \(\xi_i\), publish
\(V_i=AR_i+\xi_i G\), where each \(R_i\in\{-1,0,1\}^{a\times g}\) is an independent
difference of two uniform binary matrices. A read-once branching program makes at most
\(g+1\) reads over the bits of a secret \(s\in\mathbb Z_q^n\) (and optional selector
\(\iota\)) to evaluate \([|y-s^Tv-\iota b|_q\le n^2]\), with terminal matrices \(0,G\),
merged equal states (the same residual predicate at a given layer is one state),
and backward transition \(C=C_0+V_iK\) where \(K=\Dig(C_1-C_0)\) is
ternary with \(G\Dig(D')=D'\) and \(\Dig(0)=0\) (depending only on deeper matrices,
\(C_1-C_0\), and fixed independent digit tapes). The true-path integer lift is
\(P=\sum_i R_i K_i\), required to satisfy \(\|P\|_{\rm op}\le L_o\) except with
negligible probability. The geometry supports the full integer ball
\(\|x_L\|^2/L_o^2+\|x_R\|^2\le B_o^2\) containing all fallbacks \((-Pz,z)\) for binary
syndrome digits \(z\) (forcing \(B_o\ge\sqrt g\)), and requires a fiberwise test
separating \(c+E_0+\sum_{i=1}^a\rho_i E_i\bmod q\) from uniform by a constant positive
gap on every full-ball coefficient \(\rho=x_L+Px_R\) (where \(E_i\) are independent
centered binomials with \(2t_s\) trials, \(t_s=n^2\), independent of \(c,\rho\)).

\begin{theorem}[Class O structural bound]\label{thm:class-o}
Every system satisfying the Class~O interface requires \(q=\Omega(n^3\sqrt w)\).
\end{theorem}

\begin{proof}
\emph{Step 1: Parity forces \(L_o=\Omega(n^{3/2})\).} At \(v=(q/2,\ldots,q/2)\) and
\(b=y=0\), acceptance is even parity of the \(n\) low bits of \(s\) since \(q/2>n^2\).
Inactive reads have \(K=0\). Working backwards across the \(n\) active layers from
even-minus-odd terminal difference \(D'=G\), swapping children yields
\[
 K_\pm=\Dig(\pm D'),\qquad H'=K_--K_+,\qquad D'_{\rm next}=D'+V_iH',\qquad GH'=-2D'.
\]
First replace \(V_i\) by independent uniform matrices. Put \(r_0=\lceil n/2\rceil\).
Whenever \(\operatorname{rank}_{\mathbb F_2}(D')\ge r_0\), letting
\(r'=\operatorname{rank}_{\mathbb F_2}(H')\) and \(d'\) be the row rank of \(D'\)
modulo \(\operatorname{row}_{\mathbb F_2}(H')\), we have \(d'+r'\ge r_0\); applying
invertible row operations shows the updated \(\mathbb F_2\)-rank is \(d'\) plus the rank
of a uniform \((n-d')\times r'\) binary matrix, failing \(\ge r_0\) with probability at
most \(2^{r_0-n}\), so rank \(\ge r_0\) holds throughout except with probability at most
\(n2^{r_0-n}\). On that event, an \(r_0\times r_0\) minor of \(D'\) has odd determinant
and is invertible over \(\mathbb Z_q\), so the image of \(H'\) contains at least
\((q/2)^{r_0}\) elements, since its row span contains that of \(-2D'\). Hence each row of \(V_iH'\) hits any
target with probability at most \(2^{-(w-1)r_0}\), and the matrix \(D'_{\rm next}\) hits
any target with probability at most \(2^{-(w-1)nr_0}\). Because at most
\((1+2g^2)^{s_0}\) ternary \(g\times g\) matrices have at most \(s_0=\lfloor n^2/16\rfloor\)
nonzeros, the probability of a sparse decomposition for either sign is at most
\(2(1+2g^2)^{s_0}2^{-(w-1)nr_0}=2^{-\Omega(n^2w)}\). Transferring to real masks
\(V_i=AR_i+\xi_i G\) via Lemma~\ref{lem:lhl} (group size \(2^g\), length \(a=10g\),
telescoping over \((g+1)g\) columns) preserves \(\|K_i\|_F^2>s_0\) on all \(n-1\) non-final
active layers except with negligible probability.

Moreover, for each binary constituent column \(X\) of \(R_i\) and coordinate \(j\),
Lemma~\ref{lem:lhl} implies \(\mathbb E|\Pr[X_j=1\mid A,AX]-1/2|\le 2^{(g-a+1)/2}\), so
Markov and a union bound place all conditional bit probabilities in \([1/4,3/4]\) except
with negligible probability. Conditioning on \(A\), all individual binary column images
\(AX\), tapes, and secret bits satisfying both properties fixes all \(K_i\) while leaving
the binary columns mutually independent. Each binary coordinate has conditional
variance at least \(3/16\), so each \emph{difference} column has covariance trace at
least \(3a/8\ge a/4\). Centering the independent columns cancels cross terms, yielding
\[
 \mathbb E\bigl[\|P\|_F^2\mid\text{fixed data}\bigr]
 \ge\frac a4\sum_i\|K_i\|_F^2\ge\frac a4(n-1)s_0,
\]
hence \(\mathbb E[\|P\|_{\rm op}^2]\ge\frac1g\mathbb E[\|P\|_F^2]=\Omega(n^3)\). Since
\(\|P\|_{\rm op}\) is deterministically polynomially bounded, \(L_o=\Omega(n^{3/2})\).

\emph{Step 2: Full-ball Fourier smoothing.} Fix any \(\varepsilon>0\), choose a constant
\(K>0\) below, set \(h_0=\lfloor Kq/(n\sqrt a)\rfloor\to\infty\), and sample
\(z_1,\ldots,z_a\in[-h_0,h_0]\) independently uniformly (so \(\|z\|\le Kq/n\)). For any
nonzero frequency \(j'\bmod q\), put \(u=|j'|_q/q\le 1/2\). The Fourier coefficient of
\(z_i E_i\) is \(\cos^{2n^2}(\pi u z_i)\). If \(u\le 1/(2h_0)\), at least half of
\(z_i\in[-h_0,h_0]\) satisfy \(|z_i|\ge h_0/2\), giving
\(|\cos(\pi uz_i)|\le\exp(-2u^2z_i^2)\); if \(u>1/(2h_0)\), the geometric series gives
\(|\mathbb E[e^{2\pi\mathrm i uz_i}]|\le(2(2h_0+1)u)^{-1}<1/2\), hence
\(\mathbb E[\cos^2(\pi uz_i)]\le 3/4\). In both cases,
\[
 \mathbb E\bigl[\cos^{4n^2}(\pi u z_i)\bigr]\le 1-\frac14\min(1,n^2h_0^2u^2).
\]
Multiplying over the independent coordinates and using Parseval's identity bounds
the expected squared \(L^2\) discrepancy \(\sum_{j'\ne0}\mathbb E|\widehat\mu(j')|^2\)
of \(\sum_i z_i E_i\bmod q\) by \(qe^{-a/4}+2\sum_{j'=1}^\infty\exp(-K^2(j')^2/16)\).
This is below \(4\varepsilon^2\) for a sufficiently large constant \(K\) and then large
\(n\). By Cauchy--Schwarz some choice of \(z\) gives
\(\TV(c+E_0+\sum_i z_iE_i\bmod q,U)<\varepsilon\). If \(B_oL_o\ge Kq/n\), then
\((z,0)\) lies in the full ball, contradicting constant fiberwise separation; hence
\(q>nB_oL_o/K=\Omega(n^3\sqrt w)\). (The alternative common-radius interval hypothesis
\(t_0\ge c nU_o\), where \(U_o\) bounds the norm of every full-ball coefficient,
with uniform acceptance \(\le\beta<1\) yields the same bound directly
via \((\lfloor B_oL_o\rfloor e_1,0)\).)
\end{proof}

\subsection{Class T: Twin-slot rowwise statistical projection}\label{sec:class-t}

The masks in different programs may be shared. We first vary one local input
while keeping its masks fixed. We can then combine programs by conditioning on
the masks rather than assuming independent shifts.

Let \(T_e=t\ge1\) and \(q=2^w\ge 32(t+1)\) be polynomial, \(D=nw\), \(d=n+1\), and
\(m,o\in[n/P,nP]\) for a fixed polylogarithm \(P\) with \(m\ge 4nw\). A two-slot base
\(A\) is block diagonal with \(d\times m\) blocks whose inactive block is
\[
 A_a=\begin{bmatrix}W\\\Delta^{-1}(\omega^TW+e^T)\end{bmatrix},\qquad
 u=(-\omega,\Delta),\qquad \Delta=q/2+1,\qquad A_a^Tu=e,
\]
with \(W\) uniform, \(e_i\sim\mathrm{Binomial}(2t,1/2)-t\) independent of \(W\), and
\(\bar u\) embedding \(u\) by zeros in the other slot. Run \(b\le nP\) independent local
inputs, one read-once program per input scanning the \(D\) selector bits \(\xi_i\) in a
fixed per-program order with backward rule
\begin{equation}\label{eq:t1}
 Y_i=AR_i+\xi_i G_i,\qquad G_iK_i=C_1-C_0,\qquad C=C_0+Y_iK_i\pmod q,
\end{equation}
where each gadget matrix \(G_i\in\mathbb Z_q^{2d\times g_i}\) (\(g_i\le nP\)) is part of
the \emph{fixed initial data} (fixed prior to sampling the independent local inputs and
masks, and shared in common across independent input copies of each program), each mask
\(R_i\in\{-1,0,1\}^{2m\times g_i}\) has independent entries distributed as differences of
fair bits (independent across reads; either shared or independent across programs), and
each \(K_i\) has \(o\) columns with entries bounded by \(P\), chosen using only the
program's local input, deeper tables, fixed initial data (including \(G_i\), selectors,
bases, terminal rules, offsets, and digit tapes), and never current or shallower masks.
Let \(Y\) be the sum of root matrices plus a fixed public term, requiring exact
cancellation of the terminal sum and this term on the selected path. Assume that with
inverse-polylogarithmic probability over fixed initial data, at least \(n^2/P\)
program-column pairs are \emph{active}: for every adjacent pair of reads (holding actual
prefix and suffix fixed), the alternating terminal column \(C_{11}-C_{10}-C_{01}+C_{00}\)
differs modulo \(q\) between two independent local inputs with probability at least
\(1/P\). This is an explicit hypothesis on the input law, including when using rounding terminals
\(B_\lambda\mathbf 1_{[q/4,3q/4)}((c+U(\theta-\theta(x)))\bmod q)\) with
\(2B_\lambda[:,j]\not\equiv 0\bmod q\); the coefficient condition alone does not specify the law.

Require that except with negligible pre-payload probability (and negligible preliminary
abort), a joint noise law \(\mu\) on \(\mathbb Z_q^o\) and its translate by
\(x=Y^T\bar u\) maintain constant positive overlap, where for
\(f(z)_j=\exp(2\pi\mathrm i z_j/q)\) the pre-payload law satisfies
\(\min_j|\mathbb E_\mu f(z)_j|\ge 1/P\) and \(\|\Cov_{\mathbb R}f(z)\|_{\rm op}\le P\).

\begin{theorem}[Class T structural bound]\label{thm:class-t}
Every system satisfying the Class~T interface requires \(q\gtrsim_{\log} n^{5/2}\sqrt{T_e}\).
\end{theorem}

\begin{proof}
We measure a translation by \(\mathcal L(x)=\sum_{j=1}^o(1-\cos(2\pi x_j/q))\).
Let \(S=mtn\),
\(\rho=\min(1,DS/q^2)\), and \(H_*=n\min(1,n\rho)\). Restrict fixed initial data (losing
at most \(2^{n-m}+O(1/m)+\operatorname{negl}\)) so that \(W\) has full \(\mathbb F_2\)-rank,
\(\|e\|^2\in[mt/4,mt]\), \(e\) has at least \(m/4\) odd entries, and
\(\max_i|e_i|\le\sqrt t\log n\). By~\eqref{eq:t1} and terminal cancellation,
\[
 Y^T\bar u\equiv\sum_\lambda Z_\lambda\pmod q,\qquad
 Z_\lambda=\sum_{i=1}^D K_{i,\lambda}^T(R_i^{(a)})^Te,
\]
where the \(Z_\lambda\) are conditionally independent across programs given all masks
\(\mathcal M\). In the estimates below \(P\) denotes a sufficiently large fixed
polylogarithmic majorant of the factors from the hypotheses, including their products.

\emph{Propagation and single-input difference.} For an active program-column pair, draw
two independent local inputs sharing the fixed initial data (including the common gadget
matrices \(G_i\)) and masks \(\mathcal M\), and write \(k_i\) for the difference of their
selected digit columns. We propagate the alternating difference along the actual suffix,
exposing masks backwards. By~\eqref{eq:t1}, each update adds a fresh masked term to
the selected child combination. If its digit coefficient vanishes modulo \(q\), the
combination is unchanged. Otherwise divide the coefficient by its largest power-of-two
factor \(2^\alpha\) (\(\alpha<w\)). An odd entry gives independent fair parities in the
inactive mask rows, and full rank of \(W\) gives \(n\) fair output parities. Thus a
nonzero combination survives the suffix except with probability at most \(D2^{-n}\).
Write \(\partial\) for the two-input difference and \(d_0,d_1\) for the next read's
digit columns on the two branches. At read \(i<D\),
on the surviving variation event \(\partial(d_1-d_0)\ne0\),
\(G_ik_i=\partial(C_{1,\xi_{i+1}}-C_{0,\xi_{i+1}})+AR_{i+1}\partial(d_1-d_0)\), so any
fixed value on the right costs at most \(2^{-n}\); counting at most
\((1+g_iq)^{s_0}\le 2^{n/2}\) sparse vectors with
\(s_0=\lfloor n/(4(w+\lceil\log_2(2+g_i)\rceil))\rfloor\) yields \(\|k_i\|^2\gtrsim_{\log}
n\) with probability \(\gtrsim_{\log} 1\) (while \(\|k_i\|^2\lesssim_{\log} n\) always).
The count is modulo \(q\), so on this event a coordinate is nonzero even after reduction.

For the integer difference \(Z=\sum_i X_i\) with \(X_i=e^TR_i^{(a)}k_i\), conditional
orthogonality and sub-Gaussian moments give \(\mathbb E[Z_l^2]\ge lS/P\) (\(l<D\), active)
and \(\mathbb E[Z_l^4]\le 16(lPS)^2\) (\(l\le D\)) for partial sums \(Z_l=\sum_{i\le l}X_i\).
We deduce \(\mathbb E[1-\cos(2\pi Z/q)]\gtrsim_{\log}\rho\):
\begin{itemize}
\item If \(q^2\ge 1024P^3 S\), set \(l=\min(D-1,\lfloor q^2/(1024P^3S)\rfloor)\) and
independently resample masks for reads \(1,\ldots,l\) fixing deeper layers; the difference
\(V'\) cancels deeper wraps and satisfies \(\mathbb E[V'^2]\ge 2lS/P\),
\(\mathbb E[V'^4]\le 64(lPS)^2\). Truncating at \(|V'|\le q/2\) loses at most
\(4\mathbb E[V'^4]/q^2\le lS/(4P)\) in the second moment. For the conditional mean
\(z\) of the phase of \(Z\), the resampled phase difference has mean \(|z|^2\).
Thus \(1-|z|^2\le 2(1-\operatorname{Re} z)\) and
\(1-\cos(2\pi V'/q)\ge 8V'^2/q^2\) give \(\mathbb E[1-\cos(2\pi Z/q)]\gtrsim_{\log}
lS/(Pq^2)\gtrsim_{\log}\rho\).
\item If \(q^2<1024P^3S\), we expose read~\(1\) last. Its conditional characteristic
function is \(\prod_{j,h}\cos^2(\pi e_jk_1[h]/q)\). The product is at most
\(\exp(-4\|e\|^2\|k_1\|^2/q^2)\) when \(q^2>m\). Indeed, in this regime all the
arguments are small: \(\max_{j,h}|e_jk_1[h]|/q=O(P\log n/\sqrt q)=o(1)\).
When \(q^2\le m\), on the
event just counted it is at most \((1-4/q^2)^{m/4}\le e^{-1}\), using the odd \(e_j\)
and one nonzero residue of \(k_1\).
\end{itemize}

\emph{Combining programs and bounding overlap.} Conditioned on all masks \(\mathcal M\),
put \(a_{\lambda j}=1-|\mathbb E_{\rm input}e^{2\pi\mathrm i Z_\lambda[j]/q}|^2\). Then
\(\mathbb E[a_{\lambda j}]\gtrsim_{\log}\rho\) on active pairs and
\(\mathbb E[a_{\lambda j}^2]\lesssim_{\log}\rho^2\). At least \(n/\operatorname{polylog}(n)\)
columns have \(n/\operatorname{polylog}(n)\) active programs, so
\(A_j=\sum_\lambda a_{\lambda j}\) satisfies \(A_j\gtrsim_{\log} n\rho\) with probability
\(\gtrsim_{\log} 1\) by Paley--Zygmund. Resampling all local inputs at fixed \(\mathcal M\)
to produce shifts \(x,x'\), conditional independence gives
\(\mathbb E[\mathcal L(x-x')]\gtrsim_{\log} H_*\) and
\(\mathbb E[\mathcal L(x-x')^2]\lesssim_{\log} H_*^2\). Indeed, the conditional mean
of the \(j\)-th summand is \(1-\prod_\lambda(1-a_{\lambda j})\ge 1-e^{-A_j}\).
For the second moment, the integer differences in a column are conditionally
centered and independent. Expanding the fourth power leaves only fourth moments
and products of two conditional variances. Cauchy--Schwarz after averaging over
the masks bounds each by \(\lesssim_{\log}(DS)^2\), even for shared masks. Thus the
fourth moment of the column sum is \(\lesssim_{\log} n^2(DS)^2\). Bounding each
cosine deficit by both \(2\) and half the squared angle, then using Cauchy--Schwarz
across columns, gives the claimed second moment. Now Paley--Zygmund and
\(\mathcal L(x-x')\le 2\mathcal L(x)+2\mathcal L(x')\) yield
\(\mathcal L(x)\gtrsim_{\log} H_*\) with probability \(\gtrsim_{\log} 1\). Finally, the
real character means of \(\mu\) and its translate by \(x\) have squared distance
\(d_0^2\ge 2\mathcal L(x)/P^2\) with operator covariance norm at most \(P\), so
Chebyshev's inequality along their difference bounds overlap by
\(\min(1,4P^3/\mathcal L(x))\). Constant overlap on this \(\gtrsim_{\log}1\) event forces
\(H_*\lesssim_{\log}1\), hence \(n^2DS/q^2\lesssim_{\log}1\), i.e.,
\(q\gtrsim_{\log}n^{5/2}\sqrt{T_e}\).
\end{proof}

\subsection{Class G: Matching lower bound for the compact construction}\label{sec:class-g}

Class~G isolates the implication from small aggregate residuals to a correct decoded
equation in Section~\ref{sec:compact}. It prescribes no power of \(n\) for mask width,
seed length, or decoding radius. The requirements are as follows:
\begin{enumerate}
\item \(q=2^w\) polynomial, odd prime \(p\) with \(B\le R<p<q\), power-of-two \(B\ge 8\),
polynomial \(R\), \(1\le t\le q/4\), commitment group \(\mathbb Z_q^n\times\mathbb Z_{pq}\)
of order \(2^M p\) (\(M=(n+1)w\)), \(f\ge2\) binary levels with direct digit aggregation,
and a hiding global with independent seed \(s\in\{-1,0,1\}^L\) (arbitrary common law,
independent of uniform hiding columns).
\item Changing a linked bit in a single-pair link under the constant all-ones challenge
leaves overlap at least \(1/2\) on the global, hiding key, and at least \(R\) displayed
differences \(s-u_i\), where \(u_i\) are independent masks with i.i.d.\ coordinates
supported on an interval of length \(W_s\ge 2\) (arbitrary profile; verified for
Section~\ref{sec:compact-hiding} on a single bit link, where all aggregates have magnitude
at most \(8f+8<W\) so the fallback never fires, coupling finite dithers at cost
\(2L\delta^{32}\)).
\item Every linear zero mask in that support decodes inside the zero cell of radius
\(T<q/2\) for all mask tapes and legal keys (with error support including \(e_j=t\) for
all \(j\)), and validity, doubling, and linear aggregate conditions accept at least
distances up to \(T\).
\item \emph{Uniform affine decoding implication:} there exists at least one binary
validity/doubling matrix \(V_{\rm aux}\in\{0,1\}^{R\times 4B}\) such that for every affine
zero block on at most \(B\) variables on that key, if all validity, doubling, and linear
aggregate conditions hold within \(T\), then the decoded affine equation holds in
\(\mathbb F_p\).
\end{enumerate}

\begin{theorem}[Class G structural bound]\label{thm:class-g}
There exists an absolute constant \(c>0\) such that every system in Class~G satisfies, for
all sufficiently large \(n\),
\begin{equation}\label{eq:g1}
 q\ge c\,ptM\sqrt{\frac{RB}{\ln(4R)}}.
\end{equation}
In particular, at the compact parameters \(B\asymp n\), \(R\asymp n\log n\),
\(p\asymp n\log^2 n\), and \(t\asymp\log^2 n\), we obtain \(q=\Omega(n^3(\log n)^5)\),
matching the compact cubic upper bound \(q=\Theta(n^3(\log n)^{11})\) in polynomial
exponent up to six powers of \(\log n\).
\end{theorem}

\begin{proof}
\emph{Step 1: Smooth-translate hiding and zero-mask range.} The support need not fill
its enclosing interval. Let \(W_c\le W_s\) be the largest number of support points in
an unbroken arithmetic progression of step \(1\) or \(2\). For a shift \(|d|=1\) or
\(2\), partition the support into maximal chains of step \(|d|\). Different chains,
each enlarged by its translate, are disjoint. On a chain of length \(h'\) the shift
moves the conditional mean by \(|d|\) on a combined span \(h'|d|\), so the conditional
TV is at least \(1/h'\). Summing with the chain masses gives \(\TV\ge 1/W_c\).
If \(W_c=1\), all these shifts have disjoint supports, precluding the required overlap.
By
\(\mathcal A\le 1-\frac12\TV^2\le\exp(-1/(2W_c^2))\), the affinity across \(R\)
independent repetitions is at most \(\eta=\exp(-R/(2W_c^2))\). Condition on hiding
columns \(C'\), write \(\pi_s\) for seed probabilities, and bound overlap by affinity:
using \(\sqrt{\sum u_i}\le\sum\sqrt{u_i}\), each pair \((s,s')\) contributes at most
\(\sqrt{\pi_s\pi_{s'}}\eta^{d_H(s,s')}\) only when \(C'(s-s')=(0,q)\) (impossible for
\(s=s'\)). Because \(s-s'\in\{-2,-1,0,1,2\}^L\setminus\{0\}\) has a nonzero entry of
magnitude \(1\) or \(2\), and multiplication by \(2\) is at most \(2\)-to-\(1\) on each
of the \(n+1\) even cyclic factors (while \(p\) is odd), averaging over \(C'\) yields
\(\Pr_{C'}[C'(s-s')=(0,q)]\le 2^{n+1}/(2^M p)\). Using \(2\sqrt{\pi_s\pi_{s'}}\le
\pi_s+\pi_{s'}\) and row sum \((1+2\eta)^L\) gives
\[
 \frac12\le\frac{2^{n+1}}{2^M p}(1+2\eta)^L,
\]
hence \(4L\eta\ge M+\log_2 p-(n+1)-1\ge M/2\) eventually. Since \(e^{-x}\le 1/\sqrt{2x}\)
for \(x>0\), this yields \(LW_c\ge M\sqrt R/8\). The product of a longest chain in
every coordinate consists entirely of legal masks. At \(e_j=t\) even a step of two
changes the residual by at most \(2p(t+1)<(p-1)q\), since \(t\le q/4\) and \(q>p>8\).
Thus the connected-box argument of~\eqref{eq:f3} confines this product to one lifted
interval of span \(2T\), so
\begin{equation}\label{eq:g2}
 2T\ge ptL(W_c-1)\implies T\ge\frac{ptM\sqrt R}{32}.
\end{equation}

\emph{Step 2: The cost of decoding all affine forms.} Fix any binary
matrix \(V_{\rm aux}\in\{0,1\}^{R\times 4B}\) and restrict to its first \(B\) columns. By
Lemma~\ref{lem:azuma} and a union bound over all \(R\) rows, there exist signs
\(\sigma_1,\ldots,\sigma_B\in\{-1,1\}\) such that
\[
 \Bigl|\sum_{j=1}^B (V_{\rm aux})_{ij}\sigma_j\Bigr|\le\sqrt{2B\ln(4R)}
 \qquad\forall i\in\{1,\ldots,R\}.
\]
Negating all signs if needed, let \(b\ge B/2\) be the number of positive signs and let
\(u\) be the nearest integer to \(q/b\), so \(u\le 3q/B<q/2\) and \(|ub-q|\le B/2\).
Assign all \(B\) variables decoded value \(0\), with level-\(0\) residuals \(u\sigma_j\)
and higher-level residuals \(0\) (actual group residuals with top \(0\) and last
coordinate \(u\sigma_j\); no commitment opening is claimed). Consider the single linear
row \(\sum_{\sigma_j=+1} x_j+\sum_{\sigma_j=-1} 2x_j-1=0\), which is false (\(-1\ne0\))
in \(\mathbb F_p\). Its direct aggregate takes level \(0\) from positive signs and level
\(1\) from negative signs, so at every position its residual is \(bu-q\bmod pq\), of
distance at most \(B/2\le T\) for large \(n\) by~\eqref{eq:g2}. Every validity row sum has
magnitude at most \(u\sqrt{2B\ln(4R)}\) and every doubling row sum at most twice this.
Thus if \(q\le T\sqrt B/(6\sqrt{2\ln(4R)})\), all validity, doubling, and linear
aggregate conditions hold simultaneously while the decoded equation is false,
contradicting Property~4. Reversing that inequality and substituting~\eqref{eq:g2}
proves~\eqref{eq:g1}.
\end{proof}

\subsection{Joint conclusion and boundaries of the structural classes}\label{sec:obs-joint}

The interface need only occur in one service. Let \(\mathcal C_3\) be the union of common-modulus three-service implementations
having at least one module in: (i) Class~F with \(R,p\gtrsim_{\log} n\); (ii) Class~O;
(iii) Class~T with \(T_e\gtrsim_{\log} n\); or (iv) Class~G with \(B,R\gtrsim_{\log} n\).
For \(\mathcal C_{5/2}\) the Class~F repetition scale \(R\gtrsim_{\log}n\) is the same:
we take Class~F at \(p\gtrsim_{\log}\sqrt n\) or Class~T at
\(T_e\ge 1\). Because projecting a joint statistical comparison onto the obligated key
and observations cannot decrease overlap, and simultaneous correctness implies the local
condition on computational-basis inputs, averaging across services cannot evade any of
Theorems~\ref{thm:class-f}--\ref{thm:class-g}: every suite in \(\mathcal C_3\) satisfies
\(q\gtrsim_{\log} n^3\), and every suite in \(\mathcal C_{5/2}\) satisfies
\(q\gtrsim_{\log} n^{5/2}\), proving Theorem~\ref{thm:structural}.

The earlier sub-quartic analysis~\cite{peng-wu-v120} stayed at \(n^{7/2}\) only because
its sufficient inequalities retained \(A\asymp_{\log} n^2\), \(W\asymp_{\log} n\) with an
extra \(\sqrt n\), and a quadratic scan depth giving \(M^2H_{\rm rd}C_{\rm in}\asymp_{\log}
n^7\); no class-independent \(n^{7/2}\) lower bound follows. Conversely, our structural
bounds leave open compact sub-cubic constructions outside Class~G, and the hypothetical
residuals in Theorem~\ref{thm:class-g} do not constitute forged proofs.

\section{Literature Positioning and Finite Verification}\label{sec:comparison}

Two comparisons help interpret the bounds. For proofs, the reusable setup and the
cost per statement are different measures. For coherent access, even identical
encryption algorithms need not give the same challenge experiment.

\subsection{Related work and interface distinctions}\label{sec:related}

\paragraph{Reusable setup versus proof length.}
Building on the correlation-intractable Fiat--Shamir framework of Canetti, Chen, Holmgren,
Lombardi, G.~Rothblum, R.~Rothblum, and Wichs~\cite{cchlrrw19}, Peikert and
Shiehian~\cite{ps} established plain-LWE NIZKs for NP, and Brakerski, Koppula, and
Mour~\cite{bkm20} constructed correlation-intractable NIZKs from LPN and trapdoor hash
functions for approximable relations. Waters~\cite{waters24} introduced an LWE hidden-bits generator at
subexponential modulus-to-noise ratio, and Waters, Wee, and Wu~\cite{www} together with
Branco, Choudhuri, D\"ottling, Jain, Malavolta, and Srinivasan~\cite{branco24} (via
black-box vector trapdoor hashing) obtained dual-mode NIZKs with polynomial
modulus-to-noise ratio and linear CRS. Branco, D\"ottling, Hsieh, Jain,
Srinivasan, and Waters~\cite{branco26} (ePrint 2026/2212, revised December 3, 2026)
constructed hidden-bits generators with succinct CRS and openings from LWE (their separate
batch-opening results use additional assumptions). Champion and Wu~\cite{cw23} and
Bradley, Waters, and Wu~\cite{bww} build NIZKs from batch arguments (BARGs). Our work
targets a different cost profile: a single reusable, relation-size-independent CRS (whose
reusable public digit schedule uses \(\widetilde O(n^4)\) bits in the compact version)
paired with an explicit polynomial decision modulus \(q=\Theta(n^{5/2}(\log n)^6)\) or
\(\Theta(n^3(\log n)^{11})\), coherent quantum simulation-extractability, and unified
signing and qCCA2 reductions at \(K\le 8\).

\paragraph{Quantum simulation soundness, signatures, and tight reductions.}
Unruh~\cite{unruh12,unruh15} initiated quantum proofs of knowledge and QROM NIZKs, and
Jawale and Khurana~\cite[Corollary~4.4]{jk} obtained post-quantum simulation-extractable
NP arguments from LWE. Abdolmaleki, Chevalier, Ebrahimi, Malavolta, and Vu~\cite{ace-mv}
introduced quantum simulation-soundness with superposition simulator access and applied it
to quantum Naor--Yung encryption, extending the classical double-encryption paradigm of
Naor and Yung~\cite{ny90} and its adaptive simulation-sound CCA2 formulation by
Sahai~\cite{sah99}. Our two-slot encryption architecture follows that
quantum Naor--Yung lineage~\cite{ny90,sah99,ace-mv}, while differing explicitly in oracle semantics: our qZK
wrapper schedules coins by the full valid request \((x,w')\) rather than fixing a
witness-independent answer on a common tape, and our qSE/qSS games test exact-answer
matching over an eligibility graph (reserving legal zero-amplitude addresses, with qSS
restricting to false accepted pairs) rather than the two-pair common-randomness predicate
of~\cite[Definitions~3--4]{ace-mv}.

For quantum signatures, Boneh and Zhandry~\cite{bz} formulated superposition signing and
decryption queries, Alagic, Majenz, Russell, and Song~\cite{amrs} introduced blind
unforgeability (BU/sBU), and Chatterjee, Chung, Liang, and Malavolta~\cite{cclm} gave
plain-model BU signatures from superpolynomial-modulus LWE. Agarwal, Reimann, and
Song~\cite{ars26} proved generically that blind unforgeability implies plus-one
unforgeability with an inverse-polynomial reduction loss; by contrast, our reductions
establish strong coherent counting and BU/sBU directly with constant advantage loss
\(K\le 8\). Standard-model lattice
signature and PKE tightness predecessors include Libert, Nguyen, Passel\`egue, and
Titiu~\cite{lnpt} (simulation-sound LWE arguments and KDM-CCA2), Han, Liu, Wang, and
Gu~\cite{hlwg} (almost-tight multi-user LWE signatures and PKE under adaptive corruptions
with quadratic security-parameter loss), Catalano, Frasca, and Giunta~\cite{cfg}, and
Chairattana-Apirom, D\"ottling, Loss, Tessaro, and Wagner~\cite{dcltw} (tight
trapdoor-free signatures from search LWE in a different classical/random-oracle-style
setting). Generic standard-model CPA-to-CCA transformations include Yamada, Attrapadung,
Hanaoka, and Kunihiro~\cite{yahk} and Koppula and Waters~\cite{kw18}; Alamati and
Maram~\cite{am} studied quantum decryption access and generic standard-model qCCA-PKE
constructions from KDM security (including LPN), hash proof systems and group actions,
quantum adaptive trapdoor functions, and predicate encryption.

\paragraph{Quantum encryption challenge interfaces.}
The second valid body from the introduction separates full-image exclusion for
consuming Type-2 challenges---originating in the quantum encryption oracle model of
Gagliardoni, H\"ulsing, and Schaffner~\cite{ghs16} and its public-key formulation by
Gagliardoni, Kr\"amer, and Struck~\cite{gks21}---from exact ciphertext exclusion for
classical pairs.
Boneh and Zhandry~\cite[Definition~4.6]{bz} state the latter for symmetric encryption
and note the public-key adaptation. For the recorded-XOR challenges of Chevalier,
Ebrahimi, and Vu~\cite[Definition~3 and Fig.~1]{cev}, we distinguish the circuit
convention (\(m\ge1\)) from the literal involution (\(m\ge4M\)). We use the revised equality-based
purified Type-2 game of Benedikt--Gagliardoni--Struck~\cite[Definition~25 and
Figs.~17--19]{bgs-dec} (December 22, 2026 archived copy, distinguished from the earlier
October 2, 2026 entanglement-test copy~\cite{bgs-oct}), extended here to multiple
challenges and users under a declared tag-permutation budget.

\subsection{Finite regression verification}\label{sec:verify}

The accompanying Python script \texttt{verify.py} runs \(14\) exact finite regression
suites using only the Python standard library, with no network access, external data, or
disk writes:
\begin{center}
\texttt{OMP\_NUM\_THREADS=1 python3 -I -B -W error verify.py}
\end{center}
The suites cover parameter margins (\texttt{ledgers}, \texttt{compact\_bounds}),
ring/field openings and carry arithmetic (\texttt{openings}), signed-digit branching
evaluation (\texttt{evaluation}), mask-dependent reference measures and erasure channels
(\texttt{hiding}, \texttt{smooth\_boxes}), pairwise-independent XOR blocks, Hall matching,
and orthogonal projections (\texttt{channels}), full-rank affine codes, CEV phases, and
four-round Feistel constraints (\texttt{games}), structural lower-bound algebra for
Classes~F, O, T, and~G (\texttt{structures}, \texttt{compact\_necessity}), eight-slot
signed accounting (\texttt{losses}), degree-\(20\) grid line interpolation
(\texttt{lines}, \texttt{admissible\_grid}), and finite experiment identities
(\texttt{finite\_experiments}).

Table~\ref{tab:witnesses} records the exact minimum-dimensional (\(n=2\), \(k=16\),
\(t=256\)) parameter witnesses checked by \texttt{verify.py}. For the compact witness, the
script certifies the prime \(p=221\cdot 2^{81}+1=534345212269666095220129793\), verifies
that \(X^{20}+X^3+1\) generates all \(2^{20}-1\) nonzero elements of \(\mathbb F_{2^{20}}\)
over the actual grid size \(R=2^{40}\) (\(m_0=2^{14}\)), checks exact extreme product
opening, and interpolates the single nonzero target bit at index \(M-1\) along a diagonal
line without materializing a \(2^{40}\)-entry table. (A supplemental \(k=8\) witness
exercises rounding below the \(k\ge16\) cutoff and is excluded from the theorem's law.)
The checks verify finite identities, not the asymptotic proofs or the LWE assumption.
In particular, the two decryption rules in the opening example are tested on the
same finite image. The security bounds remain separate statements about the two
experiments, not a guarantee for their joint use.

\begin{table}[htbp]
\centering\small
\caption{Minimum-dimensional (\(n=2\), \(k=16\), \(t=256\)) witnesses verified in \texttt{verify.py}.}\label{tab:witnesses}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}L{.19\linewidth}rrrY@{}}
\toprule
Profile & \(w\) & \(M\) & \(L\) & Exact finite check \\
\midrule
Full word (\(r=16\)) & 136 & 408 & \(131{,}072\) & Extreme signed errors and padded one-read parity predictor \\
Half word (\(r=8\)) & 128 & 384 & \(131{,}072\) & Projections, box corners, and half-modulus contradiction \\
Bit only (\(r=1\)) & 128 & 384 & \(131{,}072\) & Sub-cubic commitment coordinate \(pq\) and projections \\
Compact (prime \(p\)) & 604 & 1{,}812 & \(2^{55}\) & Certified prime \(221\cdot2^{81}+1\), extreme product opening, \(\mathbb F_{2^{20}}\) line recovery \\
\bottomrule
\end{tabularx}
\end{table}

\section*{Author Contributions and Use of AI}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\begingroup
\small
\raggedright

\endgroup
\end{document}